\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,tikz}
\usepackage[left=0.99in,right=0.99in,top=0.97in,bottom=0.92in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152D41}
\definecolor{sea}{HTML}{006C67}
\definecolor{sky}{HTML}{EDF6F4}
\definecolor{rust}{HTML}{AF4A24}
\definecolor{grayink}{HTML}{43596A}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Light travel times in relativistic stars and collapse},pdfauthor={Aiden Smith}}
\newcommand{\hd}[2]{\clearpage\phantomsection\pdfbookmark[1]{#2}{head#1}%
{\sffamily\bfseries\color{sea}\small #1\par}
{\sffamily\bfseries\color{ink}\fontsize{19}{22}\selectfont #2\par}\vspace{2pt}}
\newcommand{\subh}[1]{\par\vspace{3pt}{\sffamily\bfseries\color{sea}\large #1}\par\nobreak}
\newcommand{\focus}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\colorbox{sky}{\parbox{\dimexpr\linewidth-18pt\relax}{\color{ink}#1}}\endgroup\par}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\varepsilon}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\calE}{\mathcal E}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calI}{\mathcal I}
\newcommand{\calR}{\mathcal R}

\newcommand{\trr}{\mathsf T}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{\texttt{#1}}}
\newcommand{\bref}[3]{\bibitem{#1} #2\ \ar{#3}.}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{5pt}
\thispagestyle{empty}
\pdfbookmark[0]{Light travel times in relativistic stars and collapse}{title}
{\sffamily\small\bfseries\color{sea}MATHEMATICAL RELATIVITY \hfill 3 JANUARY 2027\par}
\vspace{8pt}
{\sffamily\bfseries\fontsize{24}{28}\selectfont Light travel times in relativistic\\stars and collapse\par}
\vspace{4pt}
{\large Aiden Smith\par}
\medskip
\textbf{Abstract.}
We study transit times and the energy of radial signals in spherical relativity. For isotropic fluids with $0\le p\le\rho$, causal adiabatic response and nonnegative radial form we obtain an optical radius $L<6.99R$. For smooth tangentially isotropic hyperelastic balls under the conditions of Section 22, a speed ceiling of $1/\sqrt3$ gives $L<15R$. A graded solid with faster causal waves admits $L/R\to\infty$ at fixed compactness without regular isolated exponentially growing modes. A second material admits tuned horizonless collapse with logarithmically long transit and finite exterior frequency ratio. For a self-gravitating massless scalar with additional dominant-energy matter we obtain an $L^2$ compactness bound on incoming radiation profiles on a fixed advanced-time interval with bounded mass and smooth untrapped coverage down to vanishing radius. For subextremal or extremal charged particles and a compact annulus $m/r\ge1/3$, central pulse duration obeys a sharp power bound with exponent $\sqrt3-1$. A contracting charged cluster illustrates how bounded exterior delay can coexist with divergent internal blueshift.

\subh{What the clock measures}
In units $G=c=1$, write the metric of a static spherical star as
\begin{equation}
 \dd s^2=-A^2\dd t^2+f^{-1}\dd r^2+r^2\dd\Omega^2,\qquad
 f=1-2m/r,\qquad L=\int_0^R\frac{\dd r}{A\sqrt f}.
 \label{clock}
\end{equation}
Here $r$ is the areal radius, $M=m(R)$ and the exterior is Schwarzschild, with $t$ normalized at infinity. A radial ray crossing the center between antipodal surface points takes Killing time $2L$. A surface clock measures $2A(R)L$ for a round trip to a central reflector. The delay accumulates where $A$ is comparable to $r/R$, since each doubling of radius then adds a comparable amount to $L/R$.

\focus{\textbf{Reading guide.} Sections 2--25 study static stars and material restrictions. Sections 26--35 treat collapse and settling. Sections 36--42 give the incoming radiation theorem and can be read independently. Sections 43--47 compare central and exterior clocks. Sections 48--55 give two charged examples. Appendices A and B cover the free surface and the fluid bound.}

\subh{Finding the main estimates}
\begin{tabular}{@{}p{0.65\linewidth}rl@{}}
\toprule
Question & Section & Page\\ \midrule
Can a causal solid have an unbounded optical radius? & 3--7 & \pageref{startstar}\\
Can a signal be delayed during collapse? & 26--29 & \pageref{startfall}\\
Which incoming profiles can remain untrapped? & 36--42 & \pageref{startpulse}\\
How much does a pulse compress at the center? & 43--45 & \pageref{startcharged}\\
Can two exterior measurements hide that compression? & 48--52 & \pageref{startcounter}\\
\bottomrule
\end{tabular}

\hd{02}{What is known and what must be proved}
\subh{A long light path alone is easy to obtain}
A regular example is already implicit in Casadio et al.~\cite{cas}, equations
(28)--(36). In our notation their tangentially supported solution has
\[
 A^2=\frac{a^2+r^2}{a^2+3R^2},\qquad
 f=\frac{a^2+r^2}{a^2+3r^2},\qquad
 p_r=0,\qquad \frac{p_t}{\rho}=\frac{r^2}{2(a^2+r^2)}.
\]
Substitution in \eqref{clock} gives $L/R=3\log(R/a)+O(1)$ as $R/a\to\infty$.
This sequence approaches $R=3M$ from above. An interpretation by freely
orbiting massive particles encounters the radial shell stability condition
$m/r<1/6$ for zero cosmological constant \cite[eq.~(29)]{gair}.
The outer layers violate it.

Jusufi and Lobo \cite{jl} explicitly obtain logarithmic and power-law delays in regularized JMN models while leaving the matter dynamics open. Related effects include long optical cylinders in fluid
models with unstable branches \cite{krs}, and the divergent travel time in
singular JMN-1 geometries \cite[eq.~(15)]{shaikh}. At fixed $M,R$ the
constant-density comparison in \cite[eqs.~(16)--(18)]{uv} gives a lower
travel-time bound. Hod's upper estimate
\cite[eqs.~(27), (33)]{hod} uses a bound on $4\pi R^2\rho_{\max}$.
That quantity diverges here.

\subh{The stress response is decisive}
Anisotropic stability depends on how the stresses change \cite{dev,rap}.
Relativistic elasticity supplies a covariant way to specify those changes
\cite{beig,ksz,review}. Causal, radially stable elastic stars inside the
Schwarzschild photon sphere have been studied before \cite{elastic,scale}.
Rescaling a single dimensionless geometry preserves $L/R$. Our sequence
changes the ratio of the surface radius to a fixed material length.

A particularly close restriction appears in Maciejewski's preprint
\cite{mac}. In a free elastic annulus with $p_r=0$ in equilibrium and
constant $p_t/\rho>1/2$, the trial displacement with zero radial strain
gives an instability. Section 6 recovers its sign directly. Our ratio crosses
$1/2$ repeatedly. Stresses transmit forces between adjacent regions, and
the only free surface is at the outer cut.

\subh{Scope of the comparison}
In the static material comparison, a regular center has finite density, $f(0)=1$ and $A(0)>0$.
There is no horizon, thin shell, dissipative flux or independently moving
internal interface. Causality concerns principal wave speeds along the states used. The radial test uses the coupled energy at fixed labels. The global mode test includes both parities. The material may vary with the label.

\hd{03}{A sequence at fixed compactness}\label{startstar}
Fix a length $a>0$ once for the entire sequence. Use a dot for
$\dd/\dd\log r$ throughout the static calculations. Introduce
\begin{align}
 x&=\frac{r^2}{a^2+r^2},\qquad \tau=1-x,\qquad
 \theta=\log(1+r^2/a^2),\qquad \ee=10^{-3},\nonumber\\
 P(\theta)&=2\sin\theta-2\cos\theta,\quad
 G=1+\ee P,\quad H=xG,\quad D=1+2H . \label{profile}
\end{align}
Thus $\dot x=2x\tau$, $\dot\theta=2x$ and $0\le H\le1.003$.
Write $P_\theta=\dd P/\dd\theta$ and $F(\theta)=\sin\theta+\cos\theta$.
For any cut $R$, take
\begin{equation}
 m=\frac{rH}{D},\quad f=\frac1D,\quad
 A=\frac{1}{\sqrt{D_R}}\sqrt{\frac{a^2+r^2}{a^2+R^2}}\,
        \exp\{\ee[F(\theta_R)-F(\theta)]\}.
 \label{metric}
\end{equation}
Subscripts $R$ denote evaluation at the surface. Direct differentiation gives
$\dot A/A=H$. The unmodulated geometry ($\ee=0$) is the one on page 2.

\subh{Equilibrium and decreasing density}
The spherical static equations are
\[
 m'=4\pi r^2\rho,\qquad
 H=\frac{m/r+4\pi r^2p_r}{f},\qquad
 \dot p_r=-(\rho+p_r)H+2(p_t-p_r).
\]
Here and below primes on radial functions denote $\dd/\dd r$.
They give the solution
\begin{equation}
 p_r=0,\qquad p_t=q\rho,\quad q=H/2,\qquad
 \rho=\frac{N}{4\pi(a^2+r^2)D^2},\qquad
 N=3G+2\ee x(GP+P_\theta).
 \label{density}
\end{equation}
Indeed $m'=(HD+\dot H)/D^2=xN/D^2$.
The center is regular, with $\rho(0)=3(1-2\ee)/(4\pi a^2)$ and
$p_t=O(r^2)$. The principal stresses obey $0\le p_i\le0.5015\rho$.

To check monotonicity use $|P|,|P_\theta|,|P_{\theta\theta}|\le3$. Then
$|N-3|\le22\ee$ and
\[
 \dot N=6\ee xP_\theta+4\ee x\tau(GP+P_\theta)
      +4\ee x^2(\ee P_\theta P+GP_\theta+P_{\theta\theta}).
\]
Since $\tau+x=1$, $|\dot N|\le43\ee x$ and $|\dot N/N|\le15\ee x$.
Now $\dot H=2x\tau G+2\ee x^2P_\theta\ge-6\ee x^2$, whence
\[
 \frac{\dot\rho}{\rho}=\frac{\dot N}N-2x-\frac{4\dot H}{D}
 \le (-2+39\ee)x<0\qquad(r>0).
\]
At $R$, the lapse, $f$ and $A'/A$ match their exterior values. Thus the
induced metric and extrinsic curvature agree. Density and tangential stress
may jump to zero. Normal traction vanishes without a surface layer.

\hd{03 continued}{Why the optical radius diverges}
\subh{Where the stars end}
For each integer $j\ge2$, choose the cut $R=R_j$ with $H_R=1+\ee/4$ in
\begin{equation}
 2\pi j+\arccos(4/5)\ \le\ \theta_R\
 \le\ 2\pi j+\arccos(3/5). \label{cut}
\end{equation}
At the endpoints $P$ takes the values $-2/5$ and $2/5$.
Since $\tau=e^{-\theta}<10^{-5}$ there, $H$ crosses the target.
It is strictly increasing on this interval. Hence the cuts are unique there,
$R_j/a\to\infty$ and
\[
 \frac{M_j}{R_j}=\frac{4001}{12002},\qquad
 \frac35\le\cos\theta_R\le\frac45 .
\]
The lower bound on the cosine will also fix the sign of a boundary term.
Only the extent of the material ball and the normalization of time change.

\subh{A geometric estimate}
Equation \eqref{metric} gives the following bounds without a ray-tracing
approximation. Put $Y=\arsinh(R/a)$ and $b=\sqrt{D_R(1+a^2/R^2)}$.
Then
\begin{equation}
 b\,e^{-2\sqrt2\ee}Y\ \le\ \frac{L}{R}\
 \le\ b\sqrt{3.006}\,e^{2\sqrt2\ee}Y .
 \label{length}
\end{equation}
Indeed $\dd r/\sqrt{a^2+r^2}=\dd\arsinh(r/a)$, $1\le D\le3.006$
and $|F|\le\sqrt2$. Thus $L/R$ grows logarithmically along the sequence
while $f$ stays above $1/3.006$. The lapse is positive in each star and
becomes small in its core as $R/a$ increases.

\begin{center}
\begin{tikzpicture}[x=.56cm,y=.048cm,font=\sffamily\footnotesize]
\foreach \y in {0,20,40,60,80,100,120}{
 \draw[ink!15] (0,\y)--(17,\y);
 \node[left,grayink] at (0,\y){\y};}
\foreach \x in {0,4,8,12,16}{\node[below,grayink] at (\x,0){\x};}
\draw[grayink] (0,120)--(0,0)--(17,0);
\draw[rust,dashed,thick] (0,7)--(17,7);
\node[rust,anchor=west] at (17,7){$7$};
\draw[sea,line width=1.2pt] (2.91863,21.05536)--(4.28289,30.46687)--(5.64727,39.87917)--(7.01165,49.29147)--(11.10478,77.52836)--(16.56228,115.17755);
\foreach \x/\y in {2.91863/21.05536,4.28289/30.46687,5.64727/39.87917,7.01165/49.29147,11.10478/77.52836,16.56228/115.17755}{
\fill[sea] (\x,\y) circle (2.2pt);}
\node[rotate=90] at (-1.55,60){Optical radius $L/R$};
\node[below] at (8.5,-11){$\log_{10}(R/a)$};
\end{tikzpicture}
\end{center}
{\small\textbf{Figure 1.} Quadrature at cuts $j=2,3,4,5,8,12$. Lines guide
the eye. The dashed level is the rounded fluid bound. The first point has
$R/a\simeq829.14$ and $L/R\simeq21.06$. Inequality \eqref{length}
establishes divergence independently of these values.}

\hd{04}{One elastic material for every cut}
\subh{What is fixed when a shell moves}
Choose three scalar material coordinates $X^I$ of rank three with timelike
common kernel. Their values label matter and move with it \cite{beig}.
In equilibrium take $X=r n$, where $n$ is the radial unit vector in material
Cartesian coordinates. In the following material functions the argument
is $s=|X|$, held fixed upon displacement. Use the profiles
$H(s),D(s),q(s),\rho(s)$ of \eqref{profile}--\eqref{density}. No such
coefficient depends on $R$ or on the instantaneous gravitational potential.

Let $n=X/s$, $\gamma=I+2Hnn^\trr$ and define the normalized inverse
strain metric and strain by
\[
 C^{IJ}=g^{ab}\partial_aX^I\partial_bX^J,\qquad
 B=\gamma^{1/2} C\gamma^{1/2},\qquad E=(B-I)/2 .
\]
At rest in \eqref{metric}, $C=\gamma^{-1}$ and $E=0$. In a frame with first
axis $n$, write $h=E_{11}$, $v=(E_{21},E_{31})^\trr$, $J=(E_{ij})_{i,j=2,3}$
and $j=\Tr J$. Define
\begin{align}
 k&=4/5,\quad d=1+q,\quad
 \mu=(2/5-\ee/2)(1-H)^2+\ee/2,\nonumber\\
 \ell&=d-\mu/2,\quad K=\ell-\mu,\quad S=(k+\ell-1-3d)/4 .
 \label{moduli}
\end{align}
Use the matter action $-\int_{\{|X|<R\}}\calE\sqrt{-g}\,\dd^4x$, where
the local stored energy is
\begin{equation}
\begin{split}
 \calE/\rho={}&1+h+dj+\tfrac12(k-1)h^2+d h j\\
       &+\tfrac12(d+2K-\ell)j^2+(\mu-d)\Tr(J^2)+2S\,v^\trr v.
\end{split}\label{energy}
\end{equation}
This local law defines the material on a neighborhood of $E=0$. Its stiffness and equilibrium stress vary with the material radius. It makes no assumption about a
relaxed homogeneous state or about the large-strain response.

\subh{Regularity and force balance}
In terms of $T=\Tr E$ and $W=n^\trr E^2n$, \eqref{energy} becomes
\[
 1+dT-qh+\tfrac12(d+2K-\ell)T^2+(\mu-d)\Tr(E^2)
       +(\ell-2K)hT+2(d+S-\mu)W.
\]
The $h^2$ term cancels. Each coefficient involving $n$ vanishes at least
as $s^2$, so the apparent axis singularity is removable in Cartesian
coordinates. The same holds for $\gamma^{1/2}=I+(\sqrt D-1)nn^\trr$.
Thus the law is analytic through the center.

Metric variation gives
$T_{ab}=2\calE_{,C^{IJ}}\partial_aX^I\partial_bX^J-\calE g_{ab}$.
At $E=0$ the three spatial stresses are $(0,q\rho,q\rho)$. Diffeomorphism invariance makes the
divergence of $T$ a linear combination of the gradients of $X^I$ with
the material Euler equations as coefficients. Rank three and conservation
therefore give the bulk equations. The free boundary requires zero traction,
which holds on every cut.

\hd{05}{Causality in all propagation directions}
A pressure gradient along an equilibrium sequence is insufficient to
determine signal speeds. We compute the full plane-wave problem from
\eqref{energy}. Work in an orthonormal frame at rest with the matter and
freeze coefficients. Normalize material perturbations by $\gamma^{1/2}$.
For a spatial unit wave vector $b$, polarization $u$ and phase speed $v_*$,
the first and second strain coefficients along a rank-one variation are
\[
 E_1=(ub^\trr+bu^\trr)/2,\qquad E_2=(1-v_*^2)uu^\trr/2 .
\]
These follow by expanding the two gradients in $C^{IJ}$. Derivatives of
the label-dependent coefficients are lower order. Substituting
$E=\lambda E_1+\lambda^2 E_2$ into $\calE/\rho$, the quadratic coefficient
is $u^\trr(Q-v_*^2 I_m)u/2$.

Rotational symmetry in the tangent plane permits $b=(\alpha,\beta,0)$.
Write $X_1=\alpha^2$, $X_2=\beta^2$, $c=1+S$, $g_*=c+q$. Then
\begin{equation}
 I_m=\diag(1,d,d),\qquad
 Q=\begin{pmatrix}
 kX_1+cX_2 &g_*\alpha\beta&0\\
 g_*\alpha\beta&g_*X_1+\ell X_2&0\\
 0&0&g_*X_1+\mu X_2
 \end{pmatrix}.
 \label{acoustic}
\end{equation}
The metric equations in wave gauge have the light cone as their principal
cone. The stress has only first derivatives of the labels and the material
equations have only first derivatives of the metric, so these second-order
principal blocks separate.

\subh{A uniform gap on both sides}
We show $0<Q<I_m$ as quadratic forms. For $0\le H\le1.003$,
\[
 \ee/2\le\mu\le0.4,\quad 0.8\le\ell<d,\quad
 c=0.45-H/4-\mu/8,\quad 0.14<c\le0.45,\quad 0<g_*<0.71.
\]
All diagonal entries of both matrices $Q$ and $I_m-Q$ are positive.
In each upper $2\times2$ determinant the coefficients of $X_1^2,X_2^2$
are positive products. The mixed coefficients, respectively, are
\begin{align*}
 k\ell+c g_*-g_*^2 &= k\ell-qg_*>0,\\
 (1-k)(d-\ell)+(1-c)^2-g_*^2
 &= (1-k)\mu/2+d(0.1+\mu/4)>0 .
\end{align*}
This proves strict inequalities for every direction, including oblique
incidence. Compactness of the parameter interval and the sphere gives
uniform margins across all the stars and, by continuity, a neighborhood
of each equilibrium. Positive inertia gives a complete set of polarizations.

For fixed polarization the frequency is the square root of a positive
quadratic form in the wave vector divided by the inertia norm. Its gradient
has norm below one by the same matrix bound. Differentiating a simple
eigenvalue holds the normalized polarization fixed to first order, so the
same conclusion holds for group velocities on smooth branches.

\hd{06}{The coupled radial equations}
Use comoving labels and let $\calR(t,r)=r+\xi(t,r)$ be the perturbed
areal radius. All variations $\Delta$ below are at fixed label.
The proper radial velocity is $U=\dd\calR/\dd t_{\rm proper}$, and
$\Gamma^2=1-2m/\calR+U^2$. The proper thickness of a shell is
$\calR'\dd r/\Gamma$. Stress-energy conservation and the spherical Einstein
equations with zero heat flux give \cite[eq.~(16)]{herrera}
\begin{align}
 m'&=4\pi\calR^2\rho\,\calR',\qquad
 \frac{\dd m}{\dd t_{\rm proper}}=-4\pi \calR^2p_r U,\nonumber\\
 \frac{\dd U}{\dd t_{\rm proper}}
 &= -\frac{m}{\calR^2}-4\pi\calR p_r
 +\frac{\Gamma^2}{\rho+p_r}
 \left[-\frac{p_r'}{\calR'}+\frac{2(p_t-p_r)}{\calR}\right].
 \label{motion}
\end{align}
Here $\rho,p_r,p_t,m$ refer to the moving solution.
In the remaining formulas unvaried quantities refer to equilibrium.

\subh{Changing the stress, including the metric}
Set $y=\xi/r$. The logarithmic extension of each tangent direction is $y$
to first order. The radial extension from the shell thickness is
\[
 u=\xi'-Hy+\frac{\Delta m}{rf}.
\]
For diagonal changes let $n_i=\sqrt{B_{ii}}$ be inverse stretches.
Then $p_i=\partial\calE/\partial\log n_i-\calE$ and
$\Delta\log n_i=(-u,-y,-y)_i$. The Jacobian of the pressures with respect to $\log n_i$,
divided by $\rho$, follows from \eqref{energy} and equals
\[
 \begin{pmatrix} k&0&0\\ q&\ell&\ell-2\mu\\q&\ell-2\mu&\ell\end{pmatrix}.
\]
In particular
\begin{equation}
 \Delta\rho=-\rho(u+2dy),\qquad
 \Delta p_r=-k\rho u,\qquad \Delta p_t=-\rho(qu+2Ky).
 \label{deltas}
\end{equation}
The varied mass constraint is
$(\Delta m)'=4\pi r^2[\Delta\rho+\rho(2y+\xi')]$.
Substitution cancels all terms except
$(\Delta m)'=-4\pi r\rho\,\Delta m/f$.
Regularity gives $\Delta m(0)=0$, hence $\Delta m=0$. In particular
there is no first-order change of exterior mass. We now have
$u=\dot y+(1-H)y$.

\subh{Linear acceleration}
Use $\Delta\Gamma^2=2fHy$ and $A^{-2}\partial_t^2\xi$ for the variation
of proper acceleration. Variation of \eqref{motion} gives, with
$B_0=4\pi r^2\rho/f$,
\begin{equation}
 \frac{\rho}{fA^2}\partial_t^2\xi=-(\Delta p_r)'
 -\frac{2+H+B_0}{r}\Delta p_r
 +\frac{\rho H(1+2H)y+2(\Delta p_t-q\Delta\rho)}{r}.
 \label{linear}
\end{equation}
In particular the last numerator includes the change in the gravitational
force. Displacements here are perturbations of a self-gravitating body.

\hd{06 continued}{Why radial stability is possible}
Inserting \eqref{deltas} in the last numerator of \eqref{linear} gives
$-\rho V y$, where
\begin{equation}
 V=4K-3H(1+H)=(1-H)(4+3H)-6\mu . \label{V}
\end{equation}
This quantity changes sign. A negative value on some shells requires an
estimate on the cost of moving them relative to their neighbors.

\subh{The free radial problem}
Write $z=\log(r/a)$ so $\dot y=\dd y/\dd z$. For $y$ regular at the
center and a free surface define
\begin{align}
 w&=A\rho r^3\sqrt D,\qquad u=\dot y+(1-H)y,\nonumber\\
 \calQ[y]&=\int_{-\infty}^{z_R} w\{k u^2+Vy^2\}\,\dd z,\qquad
 \calI[y]=\int_{-\infty}^{z_R} w\frac{D r^2}{A^2}y^2\,\dd z.
 \label{forms}
\end{align}
To verify the forms, multiply \eqref{linear} by
$A r^2\xi/\sqrt f$ and integrate in $\dd r$. The logarithmic derivative
of $Ar^2/\sqrt f$ is $2+B_0$ because $\dot f/(2f)=H-B_0$.
After one integration by parts the pressure term is
$\int (Ar^2/\sqrt f)u\,\Delta p_r\,\dd r$. The boundary term vanishes
at the center and by $\Delta p_r(R)=0$ at the surface.
The same calculation with an independent test displacement gives the
symmetric bilinear form by polarization.

For time dependence $e^{i\omega t}$ one obtains
$\omega^2\calI[y]=\calQ[y]$. Equivalently
$(\calI[\partial_t y]+\calQ[y])/2$ is conserved.
Here $\Delta p_r(R)=0$ is a natural condition on the operator domain.
The trace $y(R)$ is free in the form domain. One can start with smooth
regular displacements and close the form in the weighted norm once the
estimate on the next page is established. On each finite star the
coefficient of $u^2$ is positive and $w$ is asymptotic to a positive
constant times $r^3$ near zero. Cutting off bounded regular $y$ near zero
therefore has vanishing cost. No inner boundary support is used.

\subh{A test that defeats constant pressure ratios}
For an annulus with free faces, fixed enclosed central mass and constant $H>1$, choose $\xi$ proportional to $A$.
Then $u=0$ everywhere. In the present notation tangential causality gives
$K\le d$ whenever $K=\ell-\mu$, $\ell\le d$ and $\mu\ge0$.
Thus $V\le(1-H)(4+3H)<0$. This is the obstruction in \cite{mac}.
In a regular ball $A(0)>0$, so $\xi\propto A$ violates $\xi(0)=0$ and must first be regularized near the center. It then samples regions with $H<1$ as well. Cutting the displacement off at their boundaries
incurs a positive $u^2$ cost. We next bound that cost for every test.

\focus{The distinction is mechanical. A shell cut out and given two free faces
can move differently from the same shell embedded in a solid. In the solid,
a trial displacement must extend through both adjoining regions.}

\hd{07}{A positive bound for every displacement}
Put $s_0=1-H=\tau-\ee xP$. To keep track of the cost of changing $y$
between shells, complete a square with the auxiliary function
\[
 b=\tfrac72\ee(-1+2\cos\theta),\qquad
 B_1=2s_0-\dot w/w .
\]
This $b$ is a proof device. It never enters the matter action. Expanding
the square and integrating $2wby\dot y$ gives
\begin{equation}
 \calQ[y]=\int w\left[k(u-by/k)^2+\mathcal V y^2\right]\dd z
    +w_R b_R y_R^2,\qquad
 \mathcal V=V+B_1 b-\dot b-b^2/k .
 \label{square}
\end{equation}
The inner term vanishes since $w=O(r^3)$ and $y$ is regular. The outer term is nonnegative since
$\cos\theta_R\ge3/5$. The estimates below retain substantial slack. All
finite decimals in the proof estimates are exact rationals.

\subh{Cancellation on the nearly cylindrical region}
Where $x$ is close to one, $B_1$ is close to $-2$. The leading oscillatory
term of $V$ is $-7\ee xP$. Solving the corresponding first-order equation
for a periodic correction motivates $b$. In fact
\[
 -7\ee xP-3\ee-2b-\dot b=4\ee-14\ee\tau\cos\theta .
\]
From \eqref{density} and \eqref{forms},
\[
 B_1=-1-3H+2x-\frac{\dot N}N+\frac{3\dot H}D,\qquad
 |B_1+2|\le8\tau+43\ee .
\]
For the inequality use $|H-x|\le3\ee x$, $|\dot N/N|\le15\ee x$,
$D\ge1$ and $|\dot H|\le2.006\tau+6\ee$.
Since $V=7s_0-(5.4-3\ee)s_0^2-3\ee$ and
$s_0^2\le\tau^2+6\ee\tau+9\ee^2$, we obtain
\begin{align*}
 \mathcal V\ \ge{}&
 1.6\tau+4\ee-14\ee\tau-5.4(6\ee\tau+9\ee^2)\\
 &-10.5\ee(8\tau+43\ee)-(10.5\ee)^2/0.8\\
 \ge{}&1.4\tau+3\ee .
\end{align*}
Here $7\tau-5.4\tau^2\ge1.6\tau$ and $|b|\le10.5\ee$.

\subh{Conclusion}
By \eqref{metric} and \eqref{cut}, $D r^2/A^2\le
(3.006)^2 e^{4\sqrt2\ee}R^2/(1-e^{-4\pi})<10 R^2$. Thus
\begin{equation}
 \calQ[y]\ \ge\ 3\ee\int w y^2\,\dd z\
 \ge\ \frac{3\times10^{-4}}{R^2}\calI[y].
 \label{gap}
\end{equation}
The completed square also controls $\dot y$ in weighted $L^2$ since
$s_0$ and $b$ are bounded. The closed radial energy is positive and
excludes growing radial modes. Together with \eqref{length} and
\eqref{acoustic} this proves the radial assertion. \hfill$\square$

\hd{07 continued}{How to interpret the example}
\subh{A mechanical interpretation}
The radial pressure happens to vanish in equilibrium. If a shell is
compressed radially, it develops a restoring pressure proportional to
$k\rho$. Tangentially stressed regions can therefore exchange radial
forces with their neighbors. The profile of $H$ alternates between regions where
$V$ is negative and regions where $V$ is positive. Extending the same
displacement into the latter regions raises its energy. Equation \eqref{square} quantifies the cost of trying to
move just the softer portions.

At the same time, the oscillation has a bounded primitive in the lapse.
The metric still gives roughly equal travel times for successive doublings in radius. A larger star contains more such intervals.
The surface gravitational redshift stays fixed, the central density stays
fixed, and the central redshift grows. The stars increase in both mass
and radius. Their exterior geometries agree after rescaling by the mass.

\subh{Reproducible examples}
The table uses $Y=\arsinh(R/a)$ and the change of variable
$r=a\sinh v$. For example, the dimensionless quadrature is
\[
 \frac LR=\sqrt{D_R(1+a^2/R^2)}
  \int_0^Y\!\sqrt{D}\,\exp\{\ee[F(2\log\cosh v)-F(\theta_R)]\}\,\dd v.
\]
The last two columns are sampled minima along the radius. They illustrate
the role of the derivative term in the stability proof.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Cut $j$ & $R/a$ & $L/R$ & $\min V$ & $\min\mathcal V$\\
\midrule
2 & $8.2914\times 10^2$ & 21.0554 & $-0.02163$ & 0.00399\\
3 & $1.9182\times 10^4$ & 30.4669 & $-0.02284$ & 0.00385\\
4 & $4.4389\times 10^5$ & 39.8792 & $-0.02284$ & 0.00385\\
8 & $1.2729\times 10^{11}$ & 77.5284 & $-0.02284$ & 0.00385\\
20 & $3.0012\times 10^{27}$ & 190.4759 & $-0.02284$ & 0.00385\\
\bottomrule
\end{tabular}
\end{center}
\subh{Limits of the conclusion}
The material is an inverse design with an explicit dependence on comoving
position, soft shear in the tangent plane and a tangential longitudinal
speed close to light speed. Its interest is as a counterexample to a
universal bound. Sections 20--21 give an obstruction for homogeneous
isotropic solids with zero radial pressure.

The theorem concerns a null travel time. Scattering phases, mode
excitation, dissipation and echo amplitudes require additional dynamics.
In particular the axial sector of a solid can contain shear waves
\cite{axial}. A long optical path alone gives no black-hole mimicry
theorem. The gap in \eqref{gap} is uniform in radius units. Nonlinear
stability remains open. Sections 34--35 address strong settling. Each upward crossing
of $H=1$ gives a local minimum of $A^2/r^2$, hence stable null trapping.
Slow decay for test waves \cite{keir} is compatible with mode stability.

\hd{08}{A control at the same compactness}
\textbf{Proposition.} Each cycle $j\ge2$ supplies a second star
of the same material and the same $M/R$ with a negative radial energy
direction. Thus the phase at the free surface affects stability.

Choose instead $2\pi j+\pi\le\theta_R\le2\pi j+5\pi/4$, $j\ge2$.
Now $P$ decreases from 2 to zero, giving another crossing of
$H_R=1+\ee/4$. We have $R/a>2000$ and
$b_R\le-3.5(1+\sqrt2)\ee<-8\ee$.

\subh{A uniform expansion tests this cut}
Take $y=1$, so that $\xi=r$ is regular. This is a form trial with free
surface trace. If desired, one can enforce $u(R)=0$ by modifying the
derivative in a vanishingly thin outer layer, as in Appendix B.
In \eqref{square} the integrand after division by $w$ becomes
\[
 k s_0^2+V+(B_1-2s_0)b-\dot b\ \le\ 7.2\tau+4.6\ee .
\]
Indeed $k s_0^2+V\le7s_0-3\ee$ and
$|B_1+2-2s_0|\le10\tau+49\ee$. Use the same cancellation as on page 9,
now keeping the upper signs.

Up to a factor independent of $r$,
$w=r^2\sqrt{x}\,N D^{-3/2}\exp(-\ee F)$.
Consequently $w/w_R\le 6(r/R)^2$ everywhere and
$w/w_R\le 1.1(r/R)^2$ for $r\ge10a$. The latter follows from
$x\ge100/101$, $D\ge1+2(100/101)(0.997)$ and $|N-3|\le0.022$.
Integrating the two estimates gives
\[
 \int\frac{w}{w_R}\,\dd z<0.56,\qquad
 \int\frac{w\tau}{w_R}\,\dd z\le
 3\frac{a^2}{R^2}\log(1+R^2/a^2)<1.2\times10^{-5}.
\]
Thus $\calQ[1]/w_R<-8\ee+0.56(4.6\ee)+7.2(1.2\times10^{-5})<0$.
This proves the claim. \hfill$\square$

\subh{Direct numerical check of the radial equation}
For an independent numerical sign check, integrate \eqref{linear} with $y(0)=1$,
$-\Delta p_r/\rho\to k$ at the center and solve for $\Delta p_r(R)=0$.
For clarity, with $s=-\Delta p_r/\rho$ and $\lambda=\omega^2 R^2$, the system is
\[
 \dot y=s/k-(1-H)y,\quad
 \dot s=\left(V-\lambda\frac{Dr^2}{R^2A^2}\right)y
 -(2+H+B_0+\dot\rho/\rho)s.
\]
The table gives roots for which the numerical displacement has no sampled
node. No eigenvalue approximation enters either energy proof.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Cycle & $\omega^2 R^2$ on the rising crossing &
$\omega^2 R^2$ on the falling crossing\\
\midrule
2 & $+0.000675894$ & $-0.001525267$\\
3 & $+0.000663067$ & $-0.001526048$\\
8 & $+0.000663029$ & $-0.001526050$\\
\bottomrule
\end{tabular}
\end{center}
\hd{09}{What global mode stability means here}
\textbf{Theorem.} For each ball cut as in \eqref{cut}, there is no physical
linear mode $e^{\sigma t}$ with $\Re\sigma>0$, in either parity and at any
angular degree. We use the coupled Einstein and elastic equations from
\eqref{energy}, a freely moving surface and a vacuum exterior.

\subh{Class of modes}
We take perturbations regular in Cartesian coordinates at the center,
piecewise smooth through the interior and exterior, satisfying the linear
constraints, zero Lagrangian traction and matching of the induced metric
and extrinsic curvature of the material world tube. There is no surface action.

At infinity use isolated modes, modulo gauge. We require a representative
with sufficiently fast spatial decay for the integrations below. For example,
one can take the metric and its first derivatives exponentially decreasing
there before the change to maximal slicing. This includes outgoing growing
modes with the usual Schwarzschild asymptotics
$e^{\sigma(t-r_*)}$ times powers of $r$, where
$\dd r_*/\dd r=f^{-1}$. The gauge correction may have a decaying multipole tail.

The radial proof is complete in Section 7. The remaining proof covers
each spherical harmonic of degree $l\ge1$, including the exceptional dipole.
Spherical symmetry makes it independent of the azimuthal order.

\subh{Why another test is necessary}
Some phenomenological anisotropic pressure laws give unstable polar modes
\cite{lau}. A solid sets the perturbed stress through its constitutive law.
Karlovini and Samuelsson \cite{axial} developed the axial perturbation
equations. Le et al.~\cite{le} derive a polar system for a sheared
quasi-Hookean material and find no unstable modes in the models they
sample. Neither a local acoustic test nor a finite sample settles the
spectrum of the present material.

\subh{Plan of proof}
A time slicing removes the negative trace term in the kinetic energy.
The spatial constraint is harder. We reduce it on the whole slice,
keeping the exterior gravitational field. The odd part is then a sum of
squares. In the even part, one total derivative cancels across the surface.
A second, interior derivative gives a positive surface contribution.
A finite rational calculation bounds the bulk terms for all $l$ at once.

\focus{The conclusion is exclusion of exponentially growing linear modes.
It supplies neither a decay rate nor a nonlinear stability theorem.
The proof uses no time evolution or eigenfrequency truncation.}

\hd{10}{The dynamical part of the argument}
Choose spatial coordinates comoving with the labels, so $\delta X^I=0$.
Their rank permits this throughout the ball. Extend the coordinate change
across the surface with a cutoff in the exterior. The material domain now
ends at fixed coordinate $R$ while its induced geometry can change freely.
Write $h_{ij}$ for the background spatial metric, $a_{ij}=\delta h_{ij}$,
$B^i$ for the perturbed time shift and $\alpha$ for the lapse variation.
Use $\partial_t$ for time derivatives and dots only for $\dd/\dd z$.
Put
\[
 \kappa_{ij}=\frac{\partial_t a_{ij}-({\cal L}_B h)_{ij}}{2A},
 \qquad \kappa=h^{ij}\kappa_{ij}.
\]
For lapse $N_t$ and extrinsic curvature $K_{ij}$, the bulk ADM
Lagrangian is
\[
 \int N_t\left[\frac{{}^{(3)}R+K_{ij}K^{ij}-(\Tr K)^2}{16\pi}
 -\calE\right]\dd V .
\]
The quadratic action has integrand $\mathcal T(\partial_t a,B)
-\mathcal U(a)+\langle\alpha,\mathcal C(a)\rangle$.
Here $\mathcal C=0$ is the linearized scalar constraint.
With $\dd V$ the background spatial volume, the kinetic term is
\begin{equation}
 \mathcal T=\int A\left[
 \frac{\kappa_{ij}\kappa^{ij}-\kappa^2}{16\pi}
 +\frac{\rho}{2A^2}\big(|B_r|_{\rm orth}^2+d |B_T|_{\rm orth}^2\big)
 \right]\dd V .\label{kin}
\end{equation}
The first term follows since the background has zero extrinsic curvature. The second follows from
$g^{ij}=h^{ij}-B^iB^j/A^2$ to the needed order in the shift,
with the inverse spatial metric varied separately. The potential
$\mathcal U$ is the quadratic coefficient of
$\int A(\calE-{}^{(3)}R/(16\pi))\,\dd V$ with the perturbed spatial metric.
The ADM boundary term at infinity has zero quadratic contribution
for these decays. The static equations and matching make the first
variation zero. Hence nonlinear choices of spatial metric variables
give the same quadratic form.

\subh{Making the kinetic energy positive}
A gauge change generated by $\eta\partial_t$ leaves $a$ and the labels
unchanged and adds $-A^2\nabla\eta$ to the shift. The trace changes by
\[
 A^{-1}\operatorname{div}(A^2\nabla\eta)=
 (\Delta_h-4\pi(\rho+2p_t))(A\eta).
\]
We used the static lapse equation and $p_r=0$. This is the maximal-slicing
step familiar for perfect fluids \cite[Sec.~IV]{psw}. Here the potential is
nonnegative and bounded with a jump. For a decaying mode solve for zero
trace, matching the function and normal flux. The radial
operator on $\eta$ after multiplication by $r^2 A\sqrt D$ is
\[
 \partial_r(r^2 A^2 D^{-1/2}\partial_r)-l(l+1)A^2\sqrt D .
\]
Its regular and decaying homogeneous solutions are independent by integration
against the conjugate. They give the Green solution for a rapidly decaying source,
with a tail $O(r^{-l-1})$. Thus \eqref{kin} is nonnegative in this gauge.

\hd{11}{Why the sign of the static energy suffices}
Let $a,B$ now denote complex mode amplitudes. Use the Hermitian extensions
of the two forms. Test the spatial Euler equation against the conjugate of
$a$. The lapse term drops out since $\mathcal C(\bar a)=0$. In the kinetic
pairing the first argument is $(\sigma a,B)$ and the second is $(a,0)$.
The time derivative supplies another $\sigma$. The shift equation says
that the pairing against any pure shift vanishes, so the second argument
can be replaced by $(a,B/\sigma)$. This gives
\begin{equation}
 \sigma^2\,\mathcal T(a,B/\sigma)+\mathcal U(a)=0 .
 \label{mode}
\end{equation}
Here $\mathcal T(a,B/\sigma)$ means substituting $a$ in the velocity slot.
We use the weak equations on the whole slice. The free traction and
gravitational matching remove surface work. In particular the test
does not set the surface displacement to zero.

If $\mathcal U\ge0$ and the kinetic value is positive, \eqref{mode} makes
$\sigma^2$ real and nonpositive. If the kinetic value vanishes, the maximal
condition implies $\kappa_{ij}=0$ everywhere and $B=0$ in matter. Thus
$a=\mathcal L_{B/\sigma}h$. The spatial generator $-B/\sigma$ removes the
metric variation and shift without moving the material. With those variables
zero, the trace evolution equation reduces to
$(-\Delta_h+4\pi(\rho+2p_t))\alpha=0$. Regularity, matching and decay
give $\alpha=0$ by integration. This case is pure gauge.

\subh{Spatial geometry used below}
Throughout the rest of the proof set
\[
 W=\frac{Ar}{\sqrt D},\qquad \chi=4\pi r^2D\rho,\qquad
 \dot H=D(\chi-H),\qquad \dot W/W=D-\chi .
\]
In vacuum $\chi=0$, $H=M/(r-2M)$ and $D=1+2H$ as inside.
For the spatial metric use a radial lapse $n$, angular metric $\sigma_{AB}$
and radial shift $\beta^A$,
\[
 n^2\dd z^2+\sigma_{AB}(\dd x^A+\beta^A\dd z)(\dd x^B+\beta^B\dd z),
 \quad k_{AB}=(\dot\sigma_{AB}-\mathcal L_\beta\sigma_{AB})/(2n).
\]
Write $k_s=\Tr_\sigma k$. The radial Gauss identity, after one integration
by parts on the full slice, replaces the spatial scalar curvature in the lapse-weighted
integral by
\begin{equation}
 R_\sigma+k_s^2-k_{AB}k^{AB}+2H k_s/n .\label{gauss}
\end{equation}
Indeed the unintegrated terms include $-2n^{-1}(\partial_z-\mathcal L_\beta)
k_s-2n^{-1}\Delta_\sigma n$ and $-k_s^2-|k|^2$. The angular divergence
integrates to zero. The radial divergence is taken weakly across the
material boundary, including the curvature jump if one splits the integral.
There is no independent inner boundary term at $R$.

\hd{12}{The angular modes and the axial sector}
Use real unit-normalized harmonics $Y$ on the unit sphere with metric
$\Omega$ and covariant derivative $D_A$. Define
\[
 p=l(l+1)/2,\qquad T=p(p-1),\qquad
 V_A=D_A Y\quad\text{or}\quad V_A=\epsilon_A{}^{B}D_BY ,
 \qquad T_{AB}=(D_{(A}V_{B)})^{\rm TF}.
\]
The choices are polar and axial, respectively. From $\Delta_\Omega Y=-2pY$
and the unit sphere Ricci tensor one obtains
$\int |V|^2=2p$, $\int |T_{AB}|^2=2T$ by integration by parts.
For $l=1$ the tensor vanishes and $w$ below is dropped. Take
\[
 n=r\sqrt D\,e^{uY},\qquad \beta^A=\beta V^A,\qquad
 \sigma_{AB}=r^2 e^{2vY}\Omega_{AC}(\exp(2w T))^C{}_B .
\]
In the matrix exponential $T$ denotes the raised tensor. In scalar
coefficients $T=p(p-1)$. In the axial sector set $u=v=0$.
These variables span the spatial metric perturbation without imposing
a spherical gauge on its angular part.

\subh{Matter contribution}
In the radial and unit angular frame the normalized inverse metric of
Section 4 has blocks
\[
 B_{11}=e^{-2uY},\quad B_{1A}=-e^{-2uY}\beta V_A/\sqrt D,\quad
 B_{AB}=e^{-2vY}(e^{-2wT})_{AB}
       +e^{-2uY}\beta^2 V_A V_B/D .
\]
The spatial volume acquires the factor $e^{(u+2v)Y}$. Substitution in
\eqref{energy} gives the integrated quadratic coefficient of
$\calE e^{(u+2v)Y}/\rho$,
\[
 k u^2/2+2(K-q)v^2+2\mu T w^2+p g_* \beta^2/D .
\]
In particular, the shear costs include the effect of the initial stress.

\subh{Axial modes}
Write $8\pi\mathcal U=\int W E\,\dd z$ with the integral over both regions.
For the axial choice the area element and $k_s$ have no change, since
$D_A V^A=0$. The angular curvature integral is topological and the shear of
$k_{AB}$ contributes positively. Consequently
\[
 E=T(\dot w-\beta)^2+
 \chi\left(4\mu T w^2+2p g_* \beta^2/D\right)\ge0 .
\]
The scalar constraint is automatic by parity. For the axial dipole only
the last term survives. This suffices by \eqref{mode} even though the
vacuum contribution then vanishes.

\hd{13}{Polar perturbations on the whole slice}
Set $t_0=\dot v+p\beta$, $X=t_0-u$, $C=Dp+H-1$ and $J=D(p-1)$.
Here $X$ is the mean curvature amplitude up to normalization, distinct from the material
coordinates $X^I$. Through second order,
\[
 k_s=\frac2n\left(1+t_0Y-v\beta |D_A Y|^2\right).
\]
Its first variation is $2XY/(r\sqrt D)$. The linear shear with one index
raised is $(\dot w-\beta)T^A{}_B/(r\sqrt D)$. For the angular scalar
curvature density, the first variation divided by $\sqrt{\det\Omega}$
is $4(pv+Tw)Y$, by the double divergence formula for metric variations.
Its integrated second variation vanishes by Gauss--Bonnet.

Using \eqref{gauss} and the matter term on the preceding page gives
\begin{align}
 E={}&\chi[k u^2+(4-6\mu)v^2+4\mu T w^2+2p g_*\beta^2/D]\nonumber\\
 &-\tfrac D2[u^2+4p u v+4T u w+(2v-u)^2]\nonumber\\
 &-2(1+H)[(2v-u)t_0-2p\beta v]-t_0^2+T(\dot w-\beta)^2 .
 \label{raw}
\end{align}
For example the trace part $k_s^2/2+2H k_s/n$ contributes the
$(2v-u)^2$ term and the first two terms on the last line with the signs
shown. The sign of the gravitational terms alone is indefinite.

\subh{Scalar constraint and matching}
Before the integration by parts in \eqref{gauss}, the coefficient of $Y$
in $r^2D\,\delta({}^{(3)}R)/4$ is
\[
 -\dot X+(\chi-H-2)X+(C-\chi)u+J(v+pw).
\]
Since $\delta\rho=-\rho(u+2d v)Y$, the constraint becomes
\begin{equation}
 \dot X=(\chi-H-2)X+C u+2d\chi v+J(v+pw).
 \label{con}
\end{equation}
The surface has continuous angular metric and continuous first-order
$k_s$. Indeed, the change from the spatial to the world tube normal
adds a first-order tilt times the background slice extrinsic curvature,
which vanishes. Equivalently a jump in $X$ would insert a delta function in
\eqref{con} with no matching source in the comoving coordinates.
Thus $v,w,X$ are continuous wherever present. The density may jump.

\focus{Only these traces, together with $H,D,W$, enter the total derivative
that joins the two regions. No material displacement is clamped at $R$.}

\hd{14}{Removing the constraint}
We subtract $W^{-1}\dd(W\Pi)/\dd z$ from $E$ and call the result $E_0$.
The primitives below have matching traces. At the center their
amplitudes are bounded in a regular spatial gauge and $W=O(r)$. At
infinity the assumed falloff gives $W\Pi\to0$. Hence this operation
leaves the whole integral unchanged.

\subh{Dipole, $p=1$}
For $w=0$ use $\Pi=X^2/3-2(1+H)v^2$. Substituting
$\dot v=X+u-\beta$ and \eqref{con} into the derivative gives exactly
\begin{equation}
 E_0=\chi\left[ku^2+2g_*\beta^2/D-X^2/3-4dXv/3+4Kv^2\right].
 \label{dip}
\end{equation}
The vacuum term is zero. This treatment avoids dividing by $H$ at the center.

\subh{Higher multipoles, $p\ge3$}
Now $C\ge p-1$. Define
\[
 y=X/C,\qquad \psi=v+pw-y,\qquad
 m_1=\frac{p\chi(Dy+2dw)-(J+2d\chi)\psi}{C},\qquad n_1=\dot\psi-m_1 .
\]
Writing $X=Cy$ in \eqref{con} and then using $X=t_0-u$ gives
\[
 u=\dot y+(1-H)y+m_1,\qquad
 v=y+\psi-pw,\qquad \beta=\dot w+Dy-n_1/p .
\]
Choose $\Pi=(HC-J)y^2-2Jy\psi-2(1+H)v^2$. The remaining terms are
\begin{align}
 E_0={}&\chi\,[k u^2+2p g_* \beta^2/D+V_0]
          +\frac{p-1}{p} n_1^2+\frac{2J^2}{C}\psi^2 ,\label{reduced}\\
 V_0={}&(4-6\mu)v^2+4\mu T w^2-H(Dp+3H+1)y^2
       +2H^2p y w+2H(pw-\psi)^2\nonumber\\
       &+2[3HpD/C-(1+H)^2]y\psi
       -4dpJ w\psi/C+4dJ\psi^2/C .\nonumber
\end{align}
One way to check the cancellation is to keep $m_1$ formal. After
subtracting the derivative and $(p-1)n_1^2/p$, the gravitational part is
\begin{align*}
 &-H\chi(3Dp+3H+1)y^2-4H\chi p y w+2H\chi(pw-\psi)^2\\
 &\quad+2[HJ+(Dp-1)\chi]y\psi+2(HCy-J\psi)m_1 .
\end{align*}
Inserting $m_1$ yields \eqref{reduced}. In vacuum $m_1=-J\psi/C$,
so the two terms outside the bracket give a nonnegative exterior energy.

\hd{15}{One interior inequality for all degrees}
In the open interior put $\omega=\dd\log(W\chi)/\dd z$.
We write the two systems in the common form
\[
 \lambda\dot Z=\mathsf F U-\mathsf B Z,\qquad
 E_0/\chi=U^\trr\mathsf M U+Z^\trr\mathsf V Z,\qquad \mathsf M>0 .
\]
All matrices below are real. For complex amplitudes take the Hermitian
forms or add the real and imaginary energies.

\subh{Dipole variables}
Here $\lambda=1$, $Z=(X,v)^\trr$, $U=(u,\beta)^\trr$,
$\mathsf M=\diag(k,2g_*/D)$. Equations \eqref{con} and \eqref{dip} give
\[
 \mathsf F=\begin{pmatrix}3H&0\\1&-1\end{pmatrix},\quad
 \mathsf B=-\begin{pmatrix}\chi-H-2&2d\chi\\1&0\end{pmatrix},\quad
 \mathsf V=\begin{pmatrix}-1/3&-2d/3\\-2d/3&4K\end{pmatrix}.
\]

\subh{Higher multipoles}
Take $\lambda=1/\sqrt p$, $Z=(y/\lambda,pw,\psi/\lambda)^\trr$,
$U=(u,\beta,n_1)^\trr$ and
\[
 \mathsf M=\diag(k,2p g_*/D,(1-\lambda^2)/\chi),\quad
 \mathsf F=\begin{pmatrix}1&0&0\\0&1/\lambda&\lambda\\0&0&1\end{pmatrix}.
\]
With $b=D+(H-1)\lambda^2$, $j=D(1-\lambda^2)$, define the row
\[
 m_*=\frac1b\left(\lambda\chi D,\ 2d\chi\lambda^2,\
             -\lambda(j+2d\chi\lambda^2)\right).
\]
Then $m_1=m_* Z$ and the derivative equations on the preceding page give
\[
 \mathsf B=\begin{pmatrix}\lambda(1-H)&0&0\\D&0&0\\0&0&0\end{pmatrix}
            +\begin{pmatrix}1\\0\\-1\end{pmatrix}m_* .
\]
Define $\mathsf V$ by its quadratic form
$V_0+2j^2 Z_3^2/(\chi b)$ from \eqref{reduced}, substituting
$y=\lambda Z_1$, $w=\lambda^2 Z_2$ and $\psi=\lambda Z_3$.
No negative powers of $\lambda$ remain. The control matrices enter the residual through
\[
 \mathsf F\mathsf M^{-1}\mathsf F^\trr
 =\diag(1/k,D/(2g_*),0)+\frac{\chi}{1-\lambda^2}
 (0,\lambda,1)^\trr(0,\lambda,1).
\]
The continuous interval $0\le\lambda\le0.578$ therefore covers every
degree $l\ge2$, including the high frequency limit.

\hd{16}{The two matrix certificates}
For a symmetric matrix $P=P(H,\lambda)$ define
\begin{equation}
 \mathsf R=\mathsf V+\mathsf B^\trr P+P\mathsf B
 -\lambda(\omega P+\dot H P_H)
 -P\mathsf F\mathsf M^{-1}\mathsf F^\trr P .\label{res}
\end{equation}
Direct differentiation and completion of the square give
\begin{align*}
 W E_0={}&\frac{\dd}{\dd z}\left(\lambda W\chi Z^\trr PZ\right)\\
 &+W\chi\left(\left|U-\mathsf M^{-1}\mathsf F^\trr PZ\right|_{\mathsf M}^2+
 Z^\trr\mathsf R Z\right),\qquad |v|_{\mathsf M}^2=v^\trr\mathsf M v .
\end{align*}
Only the interior uses this step. For fixed degree the inner term vanishes
since $W\chi=O(r^3)$ and the amplitudes are bounded. For the dipole use
\[
 P=\frac1{20}\begin{pmatrix}7+4H&-6-11H\\-6-11H&4+27H\end{pmatrix}.
\]
For higher multipoles use
\[
 100P=\begin{pmatrix}65&45&-37\\45&130&-62\\-37&-62&176\end{pmatrix}
 +H\begin{pmatrix}19&60&37\\60&15&62\\37&62&-170\end{pmatrix}
 +\lambda\begin{pmatrix}-62&-69&-89\\-69&-72&-136\\-89&-136&109\end{pmatrix}.
\]
At $H_R=4001/4000$ the dipole matrix has positive leading minors.
For the larger matrix the three leading minors exceed $0.48,0.073,0.006$
at each of $\lambda=0,0.578$, by substitution. Since $P$ is affine in
$\lambda$, positivity on the segment follows by convexity.

\subh{Enclosing all radial coefficients}
The actual coefficients satisfy
\begin{align*}
 \chi&=(3+\delta)H/D,\qquad \dot H=D(\chi-H),\qquad |\delta|\le0.009 ,\\
 \omega&=3-H-6H(1-H)/D+eH,\qquad |e|\le0.031 .
\end{align*}
Indeed $\delta=N/G-3=2\ee x(P(\theta)+P_\theta/G)$, where $P(\theta)$
is the scalar of Section 3. Use $P(\theta)+P_\theta=4\sin\theta$ and
$G\ge0.997$ to get $|\delta|\le0.009 x$.
Logarithmic differentiation gives
$\omega=3+H-2x+\dot N/N-3\dot H/D$.
Thus $|e|\le0.021/0.997+0.027 x/D<0.031$ since $D\ge1+1.994x$.

\hd{17}{A finite check for infinitely many modes}
For the higher multipoles alone replace $1/\chi$ in the last term
$2j^2 Z_3^2/(\chi b)$ of $\mathsf V$ by $D/(3.009 H)$. This lowers the
matrix in quadratic-form order. Denote the resulting residual by
$\widehat{\mathsf R}$, leaving the dipole unchanged. In both cases this
matrix is now affine in $\delta,e$. It suffices to check
the four corners $(\pm0.009,\pm0.031)$.

Define $\mathsf S=2g_*D\,\widehat{\mathsf R}$ for the dipole and
$\mathsf S=2g_*D b(1-\lambda^2)\widehat{\mathsf R}$ otherwise. These
factors are positive. Let $D_i$ be the $i$th leading principal minor
of $\mathsf S$. In the larger matrix only entry $(3,3)$ has a possible
pole, removed by checking $H D_3$. We need $H>0$ only in the interior
away from the central endpoint.

\subh{Reproduction by rational arithmetic}
Expand each listed quantity as $\sum a_{ij}\lambda^i H^j$ after
cancellation. For the dipole fix $\lambda=1$ before expansion.
For bidegree $(n,m)$ the Bernstein coefficients on
$[0,0.578]\times[0,1.003]$ are
\[
 B_{kl}=\sum_{i=0}^k\sum_{j=0}^l a_{ij}
 \frac{\binom{k}{i}\binom{l}{j}}{\binom{n}{i}\binom{m}{j}}
 (0.578)^i (1.003)^j,
 \quad 0\le k\le n,\quad 0\le l\le m .
\]
The Bernstein basis is nonnegative and sums to one. The table gives
strict rational lower bounds across all four corners. Decimals are exact.
\begin{center}
\begin{tabular}{@{}llrrr@{}}\toprule
Sector & Test & $(n,m)$ & Coefficients per corner & Lower bound\\ \midrule
Dipole & $D_1$ & $(0,7)$ & 8 & 0.31\\
 & $D_2$ & $(0,12)$ & 13 & 0.11\\
Higher & $D_1$ & $(6,6)$ & 49 & 0.073\\
 & $D_2$ & $(12,12)$ & 169 & 0.003\\
 & $H D_3$ & $(18,19)$ & 380 & 0.00047\\ \bottomrule
\end{tabular}
\end{center}
These $4(8+13+49+169+380)=2476$ comparisons prove positive
definiteness by Sylvester's criterion. Convexity applies to the
\emph{matrix} at the corners, before taking determinants. Including the
positive surface term and the nonnegative exterior gives $\mathcal U\ge0$.
Together with the axial calculation, \eqref{mode} and Section 7, this
proves the theorem. \hfill$\square$

\hd{18}{What a different material would have to do}
Can one remove the explicit dependence on the material label while keeping
the same equilibrium? We first allow a smooth local hyperelastic
response with tangential isotropy and the same equilibrium profiles.
Return to the radial variables and weight $w$ of Section 6.

\subh{Allowing a mixed modulus}
At fixed label, let $k,\ell,\mu$ now denote the alternate moduli and
$K=\ell-\mu$. Write
\[
 -\Delta p_r/\rho=k u+2b y,\qquad
 -\Delta p_t/\rho=(b+q)u+2K y .
\]
The difference $q$ between off-diagonal entries follows by commuting
mixed derivatives of the energy in the logarithmic inverse stretches
and differentiating $p_i=\partial_{\log n_i}\calE-\calE$.
The mass constraint is unchanged. Integrating \eqref{linear} against the
displacement as in Section 6 gives
\begin{equation}
 \calQ=\int w\{k u^2+4b u y+[4K-3H(1+H)]y^2\}\,\dd z .
 \label{generalq}
\end{equation}
Indeed the radial stress contributes $(ku+2by)u$, and the tangential
force contributes the second $2buy$.

\subh{A necessary tangential speed}
For tangential longitudinal and in-plane transverse speeds $c_L,c_T$,
$K=d(c_L^2-c_T^2)$ by the principal moduli relations
\cite{review,mac}. In fact, for $Q_{ij}=\rho^{-1}\partial p_i/\partial\log n_j$,
one has $d c_L^2=Q_{22}$, $2d c_T^2=Q_{22}-Q_{23}$ and
$2K=Q_{22}+Q_{23}$. Choose $y=A/r$, with $u=0$. Cutting it off on
$[0,\eta]$ with a smooth transition on $[\eta,2\eta]$ costs $O(\eta)$
in \eqref{generalq}, since $w=O(r^3)$ and the moduli are bounded at the
center. Thus radial stability requires
\begin{equation}
 \left\langle 4d(1-c_L^2+c_T^2)\right\rangle
 \le\left\langle 7(1-H)-3(1-H)^2\right\rangle ,
 \qquad \dd\nu=A^3\rho\sqrt D\,\dd r .
 \label{speedtest}
\end{equation}
Brackets denote averages under $\nu$. The trial is the zero-radial-strain
test of \cite{mac}, here justified by regularization in a solid ball.
The right side is fixed entirely by the geometry. The test even allows
a nonzero mixed modulus. It constrains a weighted average and permits
slower propagation in some regions.

\focus{On the rising sequence a ceiling $c_L\le0.999$ throughout the
star is incompatible with radial stability for all sufficiently large cuts.
This restriction concerns the specified geometry.}

\hd{19}{Why nearly luminal response matters}
Here is a quantitative proof of the speed restriction. Set
$\theta_R=2\pi j+\phi_j$. Then $\phi_j\to\phi$ on the increasing branch,
with $P(\phi)=1/4$ and $P_\theta(\phi)=\sqrt{127}/4$. In the coordinate
$s=\theta_R-\theta$, after removing constants independent of $s$, the
measure in \eqref{speedtest} is
\[
 e^{-s}\frac{N}{3\sqrt x}(3/D)^{3/2}e^{-3\ee F}\,\dd s,\qquad
 0<s<\theta_R .
\]
For $0\le\theta\le1$ its mass is $O(e^{-\theta_R})$ since
$x^{-1/2}=O(\theta^{-1/2})$. Elsewhere it is bounded by a constant
times $e^{-s}$. Dominated convergence applies to bounded geometric
functions having the indicated pointwise limit.

In the limit $x=1$, $H=1+\ee P(\phi-s)$.
The factor multiplying $e^{-s}$ lies between $0.98$ and $1.02$, since
$|N-3|\le0.022$, $|D-3|\le0.006$ and $|F|\le\sqrt2$.
Before inserting this factor, the first harmonic has integral
\[
 \int_0^\infty e^{-s}P(\phi-s)\,\dd s
 =\frac{P(\phi)-P_\theta(\phi)}2=\frac{1-\sqrt{127}}8 .
\]
Putting the factor back changes the unnormalized integral by at most
$0.02\cdot3$. Dropping the negative square in \eqref{speedtest} therefore
gives the necessary condition
\[
 \limsup_{j\to\infty}
 \frac{\langle 4d(1-c_L^2+c_T^2)\rangle}{\langle 4d\rangle}
 \le\frac{7\ee[(\sqrt{127}-1)/8+0.06]}{0.98(4+2\cdot0.997)}
 <0.00161 .
\]
When $c_T^2\ge0$, this implies
$\liminf_j\sup_{r\le R_j} c_L(r)\ge\sqrt{1-0.00161}>0.999$.
The estimate applies along any unbounded subsequence of stable cuts,
even with a different constitutive law for each member.

\subh{Two distinctions}
The actual law in Section 4 has a uniform strict speed margin by
Section 5. Its tangential longitudinal squared speed can be very close to
one. The inequality above explains why reducing that speed substantially
would require changing the equilibrium. No universal speed threshold for
all anisotropic stars follows.

Similarly, a small central lapse is compatible with a regular center for
each member. The limit $j\to\infty$ is a sequence of increasingly large
bodies. Its limiting redshift need not describe a single regular object.

\hd{20}{A homogeneous obstruction beyond one profile}
\textbf{Theorem.} Consider a smooth regular spherical ball with $p_r=0$
in equilibrium, positive density and a label-independent, symmetric
energy density in the three principal inverse stretches. Use a smooth
orientation-preserving spherical map to a reference metric
$\dd l^2+S(l)^2\dd\Omega^2$ regular at the center, with $S>0$ away from
it and $SS''\le2(S')^2$ wherever $S'>0$. Suppose the normalized radial
modulus $k$ is strictly positive through the closed ball and the central
shear modulus is positive. If the quadratic coefficient of the central
density is nonpositive, the radial form has a negative direction.

The reference condition includes all constant curvatures on their
regular domains. For nonnegative central reference curvature one may
replace the density condition by $k(0)\le1$. In particular the
decreasing-density stars above have no stable replacement in this class.
Zero radial pressure is an equilibrium condition only. We require a
positive radial stiffness off equilibrium.

\subh{Compatibility and the central sign}
Here $l=l(r)$, $l'>0$, and $n_r=l'/\sqrt D$, $n_t=S(l)/r$.
Let $v=\dd\log n_t/\dd z$, $J=\dd\log n_r/\dd z$ and
$e_\rho=\dot\rho/\rho$. Since the constitutive law has no explicit
position dependence, its background and incremental derivatives obey
\begin{equation}
 e_\rho=J+2dv,\qquad kJ+2bv=0,\qquad
 \dot q+q e_\rho=(b+q)J+2Kv .\label{compat}
\end{equation}
Write $H=h r^2+O(r^4)$, where $h=4\pi\rho_c/3>0$, and
$S(l)=l-\kappa_c l^3/6+O(l^5)$. If $n_t=n_0(1+\alpha r^2+O(r^4))$,
then $n_r=n_0(1+(3\alpha-g)r^2+O(r^4))$ with
$g=h-\kappa_c n_0^2/2$. Central isotropy gives $b_c=k_c-2\mu_c$.
Taking the leading terms of $p_t-p_r$ and $p_r$ gives
\[
 4\mu_c(g-2\alpha)=h,\qquad
 k_c(5\alpha-g)=4\mu_c\alpha .
\]
The density coefficient divided by $\rho_c$ is $5\alpha-g$. Hence the
density condition forces $\alpha<0$, since zero contradicts the first
identity. Alternatively suppose $g\le h$ and $k_c\le1$. Positive $\alpha$
would give $g>2\alpha$ and $t=\alpha/g\in(1/5,1/2)$, whence
\[
 k_c=\frac{h}{g}\frac{t}{(1-2t)(5t-1)}>1
\]
by $10t^2-6t+1>0$. This again forces $\alpha<0$.

\hd{21}{A negative radial direction on the full ball}
Use $\chi=4\pi r^2D\rho$, $\delta_r=\dot H/D=\chi-H$ and
$\omega=3+H+e_\rho+\delta_r$ as in the radial weight.
Introduce
\[
 C=S'(l),\qquad B=\frac{n_t}{\sqrt D\,n_r}>0,\qquad
 \tau=\chi B-H C .
\]
Then $C=B(1+v)$. Logarithmic differentiation gives
$\dot B=(3+H)C-\omega B$. Since
$\dot\chi/\chi=e_\rho+2+2\delta_r$,
\[
 \dot\tau+(1+H-\delta_r)\tau=2\chi C-H\dot C .
\]
Where $C>0$ put $\Lambda=SS''/C^2$. Using
$\dot C=C(1+v)\Lambda$ gives
\[
 \dot\tau+[1+H-\delta_r-\Lambda(1+v)]\tau=(2-\Lambda)\chi C\ge0 .
\]
Near the origin $\tau=2h r^2+O(r^4)>0$. At every point with
$C\le0$ positivity is immediate. On each remaining interval start
from a positive interior value near its left end and use the integrating
factor. This proves $\tau>0$ without dividing by $C$ at a zero.

Initially $v=2\alpha r^2+O(r^4)<0$. A zero away from the center
would give $J=e_\rho=\dot H=0$ by \eqref{compat}, so $\chi=H$ and
$C=B$, contradicting $\tau>0$. Thus $v<0$ throughout.

\subh{The displacement}
Eliminating $b,K$ in \eqref{generalq} by \eqref{compat} gives
\[
 \calQ[y]=\int w\left\{
 k[u-(J/v)y]^2+\left[-HD+\frac{\dot H}{v}\right]y^2\right\}\dd z,
 \qquad -HD+\frac{\dot H}{v}=\frac{D\tau}{Bv}<0 .
\]
Solve $\dot y=(H-1+J/v)y$ with $y(R)=1$. It cancels the entire
square and also enforces the natural pressure condition.
Since $J/v=3-g/\alpha+O(r^2)$, $y$ is asymptotic to a positive
multiple of $r^{2-g/\alpha}$. The exponent is positive by $g>2\alpha$
and $\alpha<0$. Smooth central cutoffs cost vanishing energy as
$w=O(r^3)$. Hence the trial has strictly negative energy.
\hfill$\square$

\focus{The argument removes the prescribed density and compactness
profiles. It still uses zero equilibrium radial pressure and the stated
reference geometry. A graded solid evades \eqref{compat} because a
background derivative then also differentiates its material coefficients.}

\hd{22}{A speed ceiling for arbitrary profiles}
\textbf{Theorem.} Consider a regular static spherical hyperelastic ball,
with positive interior density, $0\le p_r,p_t\le\rho$, $f>0$, a free
surface and a Schwarzschild exterior. Assume smooth coefficients with
regular finite surface limits, no internal interfaces, local tangential
isotropy, and nonnegative radial form. Material properties may vary
with the label. If all local squared material wave speeds lie in $[0,1/3]$,
then
\[
 \frac LR\le\frac{P(2M/R,0)}{10^5(1-2M/R)^2}<15 ,
\]
where $P$ is given in Section 24. In the subclass $p_r=0$ we also give a
bound for the larger speed ceiling $0.64$. Neither threshold is asserted
to be optimal. These bounds on material characteristics allow the
gravitational sector to propagate at light speed.

\subh{The general radial form}
In Sections 22--25 use $x=2m/r$, $f=1-x$, $D=1/f$,
$(u,v,t)=8\pi r^2(\rho,p_r,p_t)$ and
\[
 n=\rho+p_r,\quad \chi=4\pi r^2 D n,\quad q=(p_t-p_r)/n,\quad
 d=1+q,\quad H=(x+v)/(2f),\quad W=Ar/\sqrt D .
\]
Here $t$ denotes stress except in a time derivative, and $D$ may differ from $1+2H$.
The equilibrium equations give $\dot x=u-x$,
$\dot v=2t-(u+v)H$ and $\dot W/W=1+2H-\chi$.
With $y=\xi/r$ and $e=\dot y+(1-H)y$, normalize moduli by $n$ to obtain
\begin{align*}
 \Delta\rho&=-n(e+2dy),\qquad \Delta p_r=-nP_1,\quad P_1=ke+2by,\\
 \Delta p_t&=-n[(b+q)e+2Ky],\qquad K=\ell-\mu .
\end{align*}
Indeed $\Delta m=-4\pi r^3p_r y$ follows from the linear mass constraint
by differentiation, the background pressure equation and regularity.
Equivalently the difference from this expression solves the homogeneous
mass equation of Section 6 with $\rho$ replaced by $n$. Hence
$\Delta\Gamma^2=2fHy$ and $e$ is the radial strain.
The mixed coefficients differ by $q$ by the same pressure identity as in
Section 18. Here and below $c,g_*$ are the two radial-plane shear
coefficients normalized by $n$, and $\ell$ is the tangential longitudinal
coefficient, all in the local principal frame.

\hd{23}{Using the oblique acoustic constraint}
Varying \eqref{motion} gives
\begin{align*}
 \frac r{f A^2}\partial_t^2\xi
 ={}&\frac{\dd(nP_1)/\dd z}{n}+(2+H+\chi)P_1-2be\\
 &+[4H+H^2-v/f-2q(1-2H)-4K]y .
\end{align*}
For a check, variation of the two direct gravity terms gives
$(D-1)y+\chi P_1$. Varying the prefactor of the force gives
$H(2Hy+e+2dy+P_1)$. The gradient adds the derivative term and
$(2q-H)(e+Hy)$, while anisotropy adds
$2[P_1-(b+q)e-2Ky-qy]$. Use $D-1=2H-v/f$.
Multiplication by $W\chi y$ and integration by parts use
$\dd\log(W\chi/n)/\dd z=3+\chi$ and the free traction. Thus the
assumed radial inequality reads
\begin{equation}
 0\le\int W\chi\{ke^2+4bey+[4K-H^2-4H+v/f+2q(1-2H)]y^2\}\dd z .
 \label{genrad}
\end{equation}

\subh{Bounding the strain cost}
For a unit direction $(\alpha,\beta,0)$ the radial-plane acoustic
block and inertia are
\[
 Q=\begin{pmatrix}
 k\alpha^2+c\beta^2&(b+g_*)\alpha\beta\\
 (b+g_*)\alpha\beta&g_*\alpha^2+\ell\beta^2
 \end{pmatrix},\qquad I_m=\diag(1,d),\qquad g_*=c+q .
\]
This follows by the rank-one calculation of Section 5 at the current
state. In current orthonormal coordinates write the energy in
$E=(B-I)/2$ with first derivatives $1,d,d$ after division by $n$.
Its $E_{11}\Tr J$ coefficient is $b+d$ and the coefficient of
$2|E_{1T}|^2$ is $c-1$, so the mixed entry is as shown.

Let $s$ bound the squared speeds. Positivity gives $c,\mu\ge0$, and
$g_*\le sd$ implies $q\le s/(1-s)$ for $s<1$. Test $Q\le s I_m$
on $(U/\alpha,2/\beta)$, $U=1-2H$, then minimize the two terms in
$(\beta/\alpha)^2$ and its reciprocal. We obtain
\begin{align*}
 kU^2+4bU+4K
 &\le s(U^2+4d)-4g_*U+4|U|\sqrt{(s-c)(sd-g_*)}\\
 &\le s(U^2+4d)-4qU+4|U|\sqrt{s(sd-q)} .
\end{align*}
The last line follows from Cauchy--Schwarz applied to
$(\sqrt{s-c},\sqrt c)$ and $(\sqrt{sd-g_*},\sqrt c)$.
Zero limiting coefficients follow by continuity.

\hd{24}{A compactness-dependent bound}
Take $y=1/A$, so $e=Uy$. The free surface trace is permitted, as in
Section 6. Put $E=r/(A\sqrt f)$. At $s=1/3$, $q\le1/2$ and
$\sqrt{s(sd-q)}\le5/12-2q/3$ by squaring. The previous estimate yields
\begin{align*}
 0&\le\int E f\chi\,\mathcal B\,\dd z,\\
 \mathcal B&=(U^2+4d)/3-4H-H^2+v/f-2qU+4|U|(5/12-2q/3).
\end{align*}
Define $F=P/(10^5 f)$, $\lambda=467853/10^5$, where
$P=\sum P_{ij}x^iv^j$ with indices starting at zero and
\[
 (P_{ij})=\begin{pmatrix}
 151685&63745&-700818&115564&-47749\\
 1671935&-448996&1563835&-209812&0\\
 -4376227&998744&-948619&0&0\\
 3131339&-657969&0&0&0\\
 -579963&0&0&0&0
 \end{pmatrix}.
\]
We verify $\dd(EF)/\dd z>E(1+\lambda f\chi\mathcal B)$.
Integrate from the center where $EF\to0$ to the surface where $v=0$
and $E=R/f$. This gives the first bound in Section 22.

\subh{An exact certificate}
Use each of $+U,-U$ in place of $|U|$. Multiply the residual after
division by $E$ by $24\cdot10^5 f^2$, using
$\dot E/E=1-H+(u-x)/(2f)$ and the equilibrium equations of Section 22.
The result is a polynomial affine in $(u,t)$ since $f\chi=(u+v)/2$.
Now $v\le3x$ by integrating
$(r^3 p_r)'=r^2[p_r+2p_t-nH]\le3r^2\rho$.
Also $u\ge v$ and $0\le t\le\min(u,(u+3v)/2)$ by the energy and speed
bounds. Check the residual at
$(v,0),(v,v),(3v,3v)$ and its slopes along $(1,0),(2,1)$,
the vertices and unbounded directions of this region.

After $v=3xw$ on the unit square $(x,w)$, use the Bernstein procedure
of Appendix B.4 with equal degrees $5,5,5,4,4$, respectively.
The accepted box counts are $(49,61,13,4,10)$ and $(10,13,28,10,43)$
in sign order $+,-$. The surface test
$15\cdot10^5 f^2-P(x,0)$ uses degree four and ten boxes. All accepted
coefficients exceed one, and depth five suffices. This proves the strict
upper bound $15$. \hfill$\square$

\hd{25}{A higher speed ceiling at zero radial pressure}
When $p_r=0$, write $h=H$, $D=1+2h$ and $s=(16/25)^2$. The characteristic
bound $q=h/2\le s/(1-s)$ implies $0\le h\le512/369$.
The result at this speed is
\[
 \frac LR\le32\,P(h_R)<36,\qquad
 h_R=\frac{M/R}{1-2M/R}.
\]
It holds under the other assumptions of Section 22. The weaker constant
in this estimate accompanies a less restrictive speed ceiling.

\subh{Proof}
Use the same trial with the square root in Section 23 kept intact.
Equation \eqref{genrad} now implies
\begin{align*}
 0&\le\int \frac{r}{A\sqrt D}\,\chi\,\mathcal B_0(h)\,\dd z,\\
 \mathcal B_0&=s(5-2h+4h^2)+h^2-5h
 +4|1-2h|\sqrt{s[s-(1-s)h/2]} .
\end{align*}
Indeed $U=1-2h$, $d=1+h/2$ and $\dot h=D(\chi-h)$. Set
\[
 1000P(h)=40+3747h-6566h^2+6092h^3-2763h^4+485h^5 .
\]
The identity
\[
 \frac{\dd}{\dd z}\frac{rP}{A\sqrt D}
 =\frac{r}{A\sqrt D}\{P-hDP'+\chi(DP'-P)\}
\]
gives the assertion by integration if $DP'-P>\mathcal B_0$,
$P-hDP'>D/32$ and $P<9/8$. Here primes differentiate in $h$.

For a direct rational check, use
\begin{align*}
 X&=DP'-P-s(5-2h+4h^2)-h^2+5h,\\
 Y&=X^2-16(1-2h)^2s[s-(1-s)h/2],\\
 Z&=P-hDP'-D/32 .
\end{align*}
Convert $X,Y,Z,9/8-P$ to Bernstein form at degrees $5,10,6,5$
on eight equal intervals of $[0,512/369]$. All coefficients exceed,
respectively, $0.36,0.0048,0.0014,0.00018$. This proves all three
inequalities, with the sign of $X$ fixed before squaring. \hfill$\square$

\focus{The two results are sufficient conditions for a finite bound.
The interval between these sufficient speeds and the speed of a known
unbounded sequence remains unresolved.}

\hd{26}{A transit during gravitational collapse}\label{startfall}
The static integral \eqref{clock} has no direct time-dependent analogue.
Use the proper time between entry and exit of a radial light ray on a
spherical material surface, with antipodal clocks synchronized by symmetry.
An ideal reflection at the center gives the same interval on a single
clock. Launch at the initial instant, without waiting for the body to settle.

\textbf{Theorem.} There is a smooth local graded hyperelastic law, common
to a sequence of regular spherical balls, admitting the following exact
collapsing solutions. The surface contracts from areal radius $3R$ toward
$R$. The ratio $2m/Y$ of twice the enclosed mass to areal radius is at
most $2/9$ initially and less than $2/3$ throughout. No shells cross.
The principal stresses are nonnegative and satisfy the dominant energy
condition. All material squared wave speeds lie strictly between zero
and $0.96$ along the solutions. The transit time satisfies
\begin{equation}
 \frac{\Delta\tau}{R}=2\sqrt3\log(R/a)+O(1)
 \qquad(R/a\to\infty).\label{delay}
\end{equation}
In particular $\Delta\tau/(3R)$ is unbounded. Each finite member has a
regular center, a vacuum exterior and no future event horizon.
For a transparent body the ratio of outgoing to incoming exterior
photon frequencies tends to a strictly positive constant.
The limiting static configuration of \emph{each} evolution has a growing
radial mode. The constitutive law here differs from Section 4.

\subh{What needs proof}
Joshi, Malafarina and Narayan \cite{jmn} show how to design tangential
pressure collapse with an assigned asymptotic equilibrium. Ostrowski
\cite{ost} reconstructs Einstein-cluster trajectories and emphasizes the
radial Jacobian. A double root of a shell equation alone gives no
guarantee that different shells remain ordered. Nor does a pressure history
specify the off-trajectory wave speeds.

Here the initial map, shell law and radial Jacobian are explicit.
We first prove the timing statement using the Einstein equations. Then we
construct a position-dependent energy function of the instantaneous strain
that generates the stresses and provides strictly positive stiffness
off the path. The same material functions apply to all cuts. Their design
uses the chosen trajectory. This is an existence construction with selected
initial conditions, without a claim about a generic end state.

\focus{The initial contraction is substantial. The surface proper radial
velocity approaches $-2/3$ for large $R/a$. Initial compactness is bounded
away from the horizon. We do not assume a start from rest or from
arbitrarily dilute matter.}

\hd{27}{The shell equations}
Here $0\le s\le R$ is a material label, $a>0$ is fixed, $Y$ is the
instantaneous areal radius and $t$ is proper time at the surface. Write
\[
 x=\frac{s^2}{a^2+s^2},\quad D=1+2x,\quad m=\frac{sx}{D},
 \quad Y=\frac{s}{u},\quad u(0,s)=1/3 .
\]
The mass function has $m'>0$ for $s>0$ and $m=O(s^3)$ at the center.
The metric and the shell velocity are prescribed by
\begin{align}
 \dd s_{\rm spacetime}^2&=-N^2\dd t^2+Y_s^2 G^{-1}\dd s^2+Y^2\dd\Omega^2,
 \qquad N(t,R)=1,\nonumber\\
 U=N^{-1}Y_t&=-\sqrt x(1-u),\quad
 G=1-2m/Y+U^2=1-2xu/D+x(1-u)^2 .\label{collapse}
\end{align}
Throughout $1/3\le u\le1$ we have $1/3\le G\le2$. Define
\[
 p_r=0,\quad \rho=\frac{m'}{4\pi Y^2Y_s},\quad p_t=q\rho,\quad
 q=-\frac{uG_u}{4G}
   =\frac{xu[1+D(1-u)]}{2DG},\qquad
 \frac{N_s}{N}=2q\,\frac{Y_s}{Y} .
\]
The identity $x-2q=x(1+x)(1-u)^2/G$ yields $0\le q\le x/2$.
These formulas solve the spherical equations \eqref{motion} once the
lapse and $Y$ have been constructed. Indeed $m_t=0$ and, holding $s$ fixed,
\[
 \partial_Y G=4qG/Y,\qquad
 N^{-1}\partial_t U=\tfrac12\partial_Y(U^2)
 =-m/Y^2+2qG/Y .
\]
Also $\partial_t\log\sqrt G=2qY_t/Y=(N_s/N)Y_t/Y_s$, the zero-flux
equation. The energy equation follows by differentiating the mass
constraint. The angular equation follows from conservation and the
Einstein identities where $Y_s>0$, with continuity to the center.
The free boundary matches Schwarzschild at mass $m(R)$ by continuity
of areal radius, mass and vanishing normal stress.

\subh{The initial slice}
At entry $2m/Y=2x/(3D)\le2/9$ and $G\ge7/9$. Since $x/D\le1/3$ and $x(1-u)\le2/3$, we have $q\le3/14$.
Thus $N\ge(s/R)^{3/7}$ initially. Even the instantaneous integral
$\int_0^R Y_s/(N\sqrt G)\,\dd s$ divided by $3R$ is then less than two.
The upper estimate is $7(3/\sqrt7)/4<2$. This slice estimate is
only a comparison. We compute the actual null transit below.

\subh{How much structure is already present?}
At entry the body spans a large range of length scales. In the comoving
slicing, $2q=3/11+O(a^2/s^2)$ for $s\gg a$, while $q=O(s^2/a^2)$ at
the center. Integrating $N_s/N=2q/s$ yields
\[
 N(0,0)=C_i(a/R)^{3/11}\big[1+O(a^2/R^2)\big],\qquad C_i>0 .
\]
Thus the initial lapse has no uniform positive lower bound along the
sequence. This lapse compares the rates of material clocks relative to
the chosen slices. A frequency measured by exchanging photons also
depends on propagation through the moving body. The construction does
not produce the delay from uniformly weak initial fields.

\hd{28}{An exact shell-crossing check}
Set $z=\log(s/a)$ and $w=\log(u/(1-u))$. Define two functions of
$x,u$ by
\begin{align}
 L_1(x,u)&=\sqrt{G(x,u)}\,u x(1+x)
 \int_{1/3}^u\frac{1-v}{v^2G(x,v)^{3/2}}\,\dd v,\nonumber\\
 B&=1+(1-u)L_1 .\label{Lone}
\end{align}
Both are smooth up to the endpoint and $L_1,\partial_uL_1=O(x)$
uniformly. This $L_1$ is a Jacobian coefficient, distinct from the
optical radius. Direct differentiation gives
\begin{equation}
 u(1-u)\partial_u L_1=x-2q+(1-u)(1-2q)L_1 .
 \label{jac}
\end{equation}

\subh{Constructing a single spacetime}
Solve $w_t(t,R)=u(t,R)\sqrt{x_R}/R$ starting from $-\log 2$.
On each slice integrate $w_z=-L_1(x,u)$ inward. This is a smooth
first-order equation with integrable right side at $s=0$. At $t=0$ the
constant $w=-\log2$ solves it. The derivative with respect to the
surface value is the positive exponential of the integral of
$-u(1-u)\partial_u L_1$ in $z$. Hence $w_t>0$.
Define $N=s w_t/(u\sqrt x)$ using its smooth central limit. Then
\[
 u_t=N u^2(1-u)\sqrt x/s,\qquad
 uY_s=B\ge1,\qquad
 \partial_z\log N=x-u(1-u)\partial_uL_1+(1-u)L_1=2q B .
\]
These are precisely the required velocity, shell ordering and lapse.
Since $x=O(s^2)$, the coefficients admit smooth even expansions at the
center. In particular $G(0,u)=1$ at the center and $Y$ is linear to leading
order. A positive radial Jacobian keeps $\rho$ finite for every finite
ball. The surface solution exists for all future time, with $u_R\to1$.
As $w(s)\ge w_R$, every shell approaches $Y=s$.

\subh{Escape to infinity}
For each fixed $R$, $B$ is bounded and $q=O(x)$, so integrating
$\partial_z\log N=2qB$ gives a uniform positive lower lapse bound over
all future times. Radial outgoing rays reach the surface in finite time.
Since $Y_R>2m(R)$ and the exterior is Schwarzschild, they escape to future
null infinity. This verifies the horizon statement independently of the
absence of trapped spheres.

\hd{29}{Timing the light while the star moves}
Let $w_i(s)$ and $w_o(s)$ be the values on the incoming and outgoing
segments. Put $P_1=\sqrt x B/\sqrt G$. The null equation
$\dd t/\dd s=\pm Y_s/(N\sqrt G)$ gives the two exact equations
\[
 \frac{\dd w_i}{\dd z}=-L_1-P_1,\qquad
 \frac{\dd w_o}{\dd z}=-L_1+P_1 .
\]
Take $w_i(R)=-\log2$ and match $w_i(0)=w_o(0)$ at the center.
All terms are integrable there. Each shell is met a second time later,
so $w_o(s)\ge w_i(s)$ by strict increase of $w$ in time.

With $\eta=\arsinh(s/a)$ one has $\dd\eta=\sqrt x\,\dd z$.
Since $P_1\ge\sqrt{x/2}$ and $L_1\ge0$,
\[
 w_i(s)\ge-\log2+(\eta_R-\eta)/\sqrt2,\qquad
 1-u_o\le1-u_i\le2e^{-(\eta_R-\eta)/\sqrt2}.
\]
Also $\partial_u P_1=O(\sqrt x)$ uniformly on the compact parameter
rectangle. Subtract the two ray equations, using subscripts to indicate
evaluation on each ray. With $w_f=w_o(R)$,
\begin{align*}
 w_f+\log2
 &=\int_{-\infty}^{z_R}(P_{1,o}+P_{1,i}+L_{1,i}-L_{1,o})\,\dd z\\
 &=2\int_0^{\eta_R}\sqrt{1+2\tanh^2\eta}\,\dd\eta+O(1)
 =2\sqrt3\,\log(R/a)+O(1).
\end{align*}
Indeed replacing $u$ by one on each leg makes the two $L_1$ terms
cancel. The integrated error is bounded by a constant times
$\int_0^{\eta_R}e^{-(\eta_R-\eta)/\sqrt2}\dd\eta$. At the surface
$\dd t/R=(1+e^{-w})\,\dd w/\sqrt{x_R}$, whence exactly
\[
 \frac{\Delta\tau}R=\frac{w_f+\log2+2-e^{-w_f}}{\sqrt{x_R}} .
\]
This proves \eqref{delay}, including the launch time.

\begin{center}
\begin{tabular}{@{}rrrr@{}}\toprule
$R/a$ & $\Delta\tau/R$ & $\Delta\tau/(3R)$ & $\Delta\tau/R-2\sqrt3\log(R/a)$\\\midrule
$10$ & 9.8758 & 3.2919 & 1.8994\\
$100$ & 17.8027 & 5.9342 & 1.8499\\
$1000$ & 25.7783 & 8.5928 & 1.8492\\
$10^8$ & 65.6603 & 21.8868 & 1.8491\\\bottomrule
\end{tabular}
\end{center}
The values illustrate numerical integration of both ray equations.
The estimate requires only a bounded remainder.

\subh{Why contraction matters}
When the ray reaches a shell many logarithmic intervals below the surface,
that shell has nearly reached its final radius. The incoming and outgoing
contributions of $L_1$ then cancel to leading order. The remaining
integrand is the one for the equilibrium optical distance in surface time.
The derivation bounds the error while the ray is in flight.

\hd{29 continued}{The delay and redshift seen from outside}
For a transparent body we can compare exterior photon energies. Such
comparisons for collapsing dust were studied by Ortiz and Sarbach
\cite{os}. Here the exit can be arbitrarily late in radius units while
the outgoing frequency remains a positive fraction of the incoming one.

Let $T$ be Schwarzschild time, $\dd r_*/\dd Y=(1-2M/Y)^{-1}$, and
$V=T+r_*$, $W=T-r_*$. Along the moving surface its normalization gives
\[
 \frac{\dd T}{\dd\tau}=\frac{\sqrt G}{1-2M/Y},\qquad
 \frac{\dd V}{\dd\tau}=\frac1{\sqrt G-U},\qquad
 \frac{\dd W}{\dd\tau}=\frac1{\sqrt G+U}.
\]
Compare the outgoing ray to a prompt outward marker sent at entry
toward the detector from the opposite surface point. By symmetry their
retarded-time difference is $W_f-W_i$. Since $1-2M/Y\ge1/3$ and
$\dd W/\dd\tau=\sqrt{D_R}+O(1-u_R)$, integration gives
\[
 (W_f-W_i)/R=6\log(R/a)+O(1).
\]
Indeed $\int (1-u_R)\dd\tau/R=O(1)$ by the formula for $\dd t/R$ in
Section 29. A static detector at radius $bR$, $b>3$, multiplies the
interval by $\sqrt{1-2M/(bR)}$.

\subh{How the separation of neighboring photons changes}
Vary the entry value $w_0$ from $-\log 2$ toward later times, keeping
the spacetime fixed. Set $y=\eta_R-\eta$ and
$F_{i,o}=L_1/\sqrt x\pm B/\sqrt G$, with plus on entry. Then
$\dd w_{i,o}/\dd y=F_{i,o}$, with continuous central limits. Matching
at $y=\eta_R$ gives the one-sided derivative
\[
 \log\frac{\dd w_f}{\dd w_0}
 =\int_0^{\eta_R}(\partial_w F_i(x,w_i)-\partial_w F_o(x,w_o))\dd y .
\]
Both derivatives are bounded by $C e^{-y/\sqrt2}$ by Section 29.
At fixed $y$, $x\to1$ and $w_o\to\infty$ by boundedness of $F_o$ and
divergence of $w_f$. The incoming solution converges on compact intervals
to $w'=F_i(1,w)$, $w(0)=-\log 2$. This solution tends to infinity.
Dominated convergence and $(\log F_i(1,w))'=\partial_w F_i(1,w)$ give
\[
 J_\infty=\lim\frac{\dd w_f}{\dd w_0}
 =\frac{F_i(1,+\infty)}{F_i(1,-\log2)}
 =(\sqrt3+L_1(1,1))\sqrt{11}/3 .
\]
The photon frequency ratio in exterior Killing units is
$\dd V_i/\dd W_f$ by propagation of successive wavefronts. Inserting
$\dd\tau/\dd w=R/(u\sqrt{x_R})$ at both ends yields
\[
 \lim\frac{\nu_{\rm out}}{\nu_{\rm in}}
 =\frac{\sqrt3}{J_\infty(\sqrt{11}/3+2/3)}\simeq0.29848 .
\]
One independent numerical check integrates the geodesic equation for
$\gamma=N\dd t/\dd\lambda$ with affine parameter $\lambda$. It gives
$\dd\log\gamma/\dd s=-N_s/N\mp U_s/\sqrt G$ with the upper sign on exit,
since $\partial_t(Y_s/\sqrt G)=N U_s/\sqrt G$. The exterior energies are
$\gamma(\sqrt G\pm U)$, with plus on exit. At $R/a=1000$ their ratio
is $0.29848034$. These radial rays give no transmission amplitude or
brightness for a finite beam.

\hd{30}{An elastic law for the collapsing family}
The geometry alone prescribes no wave speeds. We construct a smooth
stored energy on a neighborhood of the strains visited. Fix the length
$a$ and take Cartesian labels of radius $s$. Here $C$ is the positive
inverse strain matrix of gradients of those labels in the material rest
frame, without the normalization of Section 4. The path has eigenvalues
$n_r^2,n_t^2,n_t^2$ with
\[
 n_t=u,\qquad n_r=\sqrt G\,u/B,\qquad
 j=\frac{\dd\log n_r}{\dd\log u}\bigg|_s=\frac{1-x+uL_1}{B}.
\]
The last equality follows from \eqref{jac}. We verify $0\le j<1.30$
in Section 32. Set $d=1+q$, $Q_1=u q_u$ and choose the normalized moduli
\begin{align}
 k&=0.9,\quad b=-kj/2,\quad K_0=q d+Q_1/2,\quad
 K=K_0+kj^2/4,\nonumber\\
 \ell&=0.9d,\qquad\mu=\ell-K,\quad
 c=0.45+0.225j-q/2,\qquad g_*=c+q .\label{dmod}
\end{align}
Only $c$ and hence $g_*$ will have a small smooth correction near the center.

\subh{Strain coordinates}
Write $E=\tfrac12\log C$, $M_0=\Tr E/3$, $t_0=\Tr E_{TT}/2$,
$h=E_{11}-t_0$, $T=E_{TT}-t_0 I$ and $V=E_{1T}$ relative to the
radial label direction. Along the path $\dd M_0/\dd\log u=(j+2)/3>0$.
Thus, at fixed $x$, we can evaluate path functions at the unique $u$
corresponding to $M_0$. Denote the path value of $h$ by $h_p$.
This defines smooth functions of $x,M_0$ including the endpoints by
local extension. Put $F=G^{-1/2}$, $Z=[k(j+2)^2+2Q_1+4q^2]/9$ and
$\Delta=h-h_p$. Use the local law
\begin{equation}
 \calE=\frac{m'(s)}{4\pi s^2}e^{3M_0}F
 \left[1-\frac{2q}{3}\Delta+\frac Z2\Delta^2
 +\mu\Tr(T^2)+2\gamma|V|^2\right].
 \label{dynamiclaw}
\end{equation}
The factor $m'(s)/s^2$ has a positive smooth central limit.
No coefficient requires a clock, the radius of the outer cut or
a solution of the time-dependent field equations during evolution.
The integral in \eqref{Lone} defines a fixed material function.

\hd{31}{Stress response and central smoothness}
On the path $e^{3M_0}=n_r u^2$, so \eqref{dynamiclaw} gives exactly
$\rho=m'/(4\pi Y^2Y_s)$. Let $W_0$ denote $F$ times the bracket there,
and write $a_r=\log n_r$ in a diagonal strain. At fixed $t_0$,
$\partial_{a_r}=\partial_{M_0}/3+\partial_h$.
Use $\dd\log F/\dd\log u=2q$ and
$\partial_{a_r}\Delta=3/(j+2)$ on the path. Differentiation yields
\[
 W_{0,a_r}=0,\qquad
 \frac{W_{0,a_r a_r}}F=\frac{9Z-2Q_1-4q^2}{(j+2)^2}=k .
\]
The derivative of $W_0$ for equal tangential log stretches at fixed
$a_r$ is $2q F$. Thus $p_r=0$, $p_t=q\rho$. Differentiating these
pressures along $\log u$ gives $kj+2b=0$ and
$Q_1+q(j+2d)=(b+q)j+2K$, as required. Opposite tangential increments
give the shear modulus $\mu$.

\subh{The other shear coefficient}
Put $P=h_p/\sinh h_p$ and
$\pi_t=[h_p-(e^{2h_p}-1)/2]/\sinh^2 h_p$, with limits $1,-1$.
For a perturbation of the normalized inverse strain by an off-diagonal
entry $2\eta$ in the radial--tangential plane, the corresponding
logarithmic off-diagonal entry is $P\eta+O(\eta^3)$ and the tangential
diagonal change is $\pi_t\eta^2+O(\eta^4)$. These follow by diagonalizing
the two by two block with diagonal $n_r^2,n_t^2$ and off-diagonal
$2\eta n_r n_t$. Including the determinant in \eqref{dynamiclaw}
gives $c=\gamma P^2+q\pi_t/2$. Use this to set $\gamma$ to realize
\eqref{dmod} away from the origin.

\subh{Removing the preferred axis at the center}
Near $x=0$ instead set $\gamma_c=9Z/16+\mu/4$.
With $n$ the radial unit label and $E'=E-M_0I$,
\[
 h=\tfrac32 n^\trr E'n,\quad
 |V|^2=n^\trr(E')^2 n-4h^2/9,\quad
 \Tr T^2=\Tr (E')^2-2h^2/3-2|V|^2 .
\]
This choice cancels the $h^2$ coefficient after rewriting the law.
At $x=0$, $h_p=q=0$, $j=1$ and $\gamma_c=\mu=0.675$.
The remaining direction-dependent coefficients are $O(x)$ and multiply
at most $n_i n_j$. The result is smooth in Cartesian labels. Blend
smoothly to the outer value in a sufficiently small fixed collar of
the center. The change in $c$ is uniformly below $0.001$ by continuity.

\hd{32}{Checking the dynamical wave cones}
Here are finite tests on $0\le x\le1$, $1/3\le u\le1$.
Set $A_0=DG$, $B_0=xu[1+D(1-u)]$ and
\[
 K_4=B_0(2A_0+B_0)+u[(\partial_u B_0)A_0-B_0\partial_u A_0]
     =4 A_0^2 K_0 .
\]
After $u=(1+2t)/3$, the degree-four tensor Bernstein coefficients of
$K_4/x$ are at least $14/9$. Those of
$1.8 A_0(2A_0+B_0)-K_4-1.56 A_0^2$ are at least $209/1800$
after the midpoint test of Appendix B.4 with seven accepted boxes at
depth at most two. Hence $K_0\ge0$ and $0.9d-K_0>0.39$.

\subh{A rational enclosure of the single integral}
Use 64 equal intervals in $x$ and 128 in $u$, including both ends.
On each strip $x\in[p,P]$ accumulate a sum $S$ from zero, in increasing
order of the cells $u\in[t,T]$. At each cell set
\begin{align*}
 g_-&=1-2PT/(1+2P)+p(1-T)^2,\qquad
 g_+=1-2pt/(1+2p)+P(1-t)^2,\\
 S&\ \leftarrow\ S+\frac{(T-t)(1-t)}{t^2g_-\sqrt{g_-}},\qquad
 L_+=\sqrt{g_+}\,T P(1+P)S .
\end{align*}
These bound the integral and prefactor in \eqref{Lone} separately.
Round the lower square root down to a multiple of $10^{-9}$ using
integer square root and the upper one down then add $10^{-9}$.
Exact fractional evaluation gives $L_+<1.282$ and
$1-p+T L_+<1.298$ on every cell. Therefore $0\le j<1.30$ and
$0.00975<\mu\le\ell$.

\subh{All directions}
In the acoustic block of Section 23, before the small central adjustment,
$0.2\le c\le0.7425$, $g_*/d\le0.7425$ and $b+g_*=0.9-c$.
For $Q$ the determinant mixed coefficient is at least $0.81-0.701^2>0$.
For $0.96 I_m-Q$ the factors $0.96-c$ and $0.96d-g_*$
both exceed $|b+g_*|$, even after the adjustment. The pure coefficients
are positive by the diagonal bounds. The remaining polarization has
stiffness $g_*\alpha^2+\mu\beta^2$ and inertia $d$. This proves the
strict wave-speed claim for the entire trajectory.

\hd{33}{The moving surface and the unstable endpoint}
\subh{A local free-surface check}
The argument of Appendix A in the instantaneous rest frame now uses
\[
 M=\diag(k,g_*),\quad V=\diag(c,\ell),\quad
 C=\begin{pmatrix}0&b\\-g_*&0\end{pmatrix}.
\]
For displacement amplitudes $p$ the integrand is
$p'^\trr M p'+2p'^\trr C p+p^\trr Vp$.
Put $a_1=\sqrt{k\ell}$, $d_1=\sqrt{c g_*}$,
$t=(b+g_*)/(a_1+d_1)$ and $s=\sqrt{1-t^2}$. Then
\[
 T=C-M^{1/2}\begin{pmatrix}-s&t\\-t&-s\end{pmatrix}V^{1/2}
\]
is symmetric with positive diagonal. Its determinant is
$[(a_1^2-b^2)d_1-a_1g_*q]/(a_1+d_1)$. For the unadjusted
coefficients $a_1^2>b^2$ and
$c(a_1^2-b^2)^2-a_1^2g_*q^2>0$ on the full rectangle.
Indeed at $q=x/2$, $j=1.3y$ the degree-five tensor Bernstein coefficients
on the unit square all exceed $0.073$. Thus $T>0$. The free surfaces in
our sequence are outside the central correction. Replacing $s$ in the
matrix by a slightly smaller positive number preserves $T>0$ and makes
$V-(C-T)^\trr M^{-1}(C-T)>0$. Completion as in Appendix A proves a
positive frozen principal energy. This is a local check only.

\subh{Instability is unavoidable for this trajectory}
At $u=1$ the equilibrium has $H=x$, $G=1/D$, $q=x/2$, $q_u=0$
and $j=1-x+L_1(x,1)$. In \eqref{generalq} the radial integrand divided
by $w$ becomes exactly
\[
 k(u_{\rm strain}-jy)^2-xD y^2,\qquad
 u_{\rm strain}=\dot y+(1-x)y.
\]
Use $y(R)=1$, $\dot y=L_1(x,1)y$. This is regular since
$L_1=O(x)$, and it cancels the square and radial traction everywhere.
With time normalized at the surface, $N_e^2=(a^2+s^2)/(a^2+R^2)$,
so $xD=D s^2/[N_e^2(a^2+R^2)]$. Polarizing against every test
therefore gives an exact eigenmode
\[
 \omega^2=-1/(a^2+R^2).
\]
The contracting solution approaches an unstable equilibrium along a
tuned trajectory. The existence and delay theorem of Section 26 follows
without stability of the endpoint. \hfill$\square$

\hd{34}{Can the stable balls be endpoints of collapse?}
Return now to the material and rising cuts of Sections 3--7.
A conservative obstruction applies to strong settling at fixed material
content. The basic energy principle has precedents in the mass variation
of spherical fluid models \cite{hard}. We give the estimate directly for
these elastic balls.

\textbf{Proposition.} At fixed cut, the equilibrium mass is a strict
local minimum among constrained smooth spherical data near equilibrium
at the same material labels. Consequently a nonstationary, smooth,
lossless spherical solution with a free surface cannot converge strongly
to this ball in the topology below. This leaves open a transient passage
through a region of high redshift.

\subh{The nonlinear mass constraint}
Use $r$ for the equilibrium areal label, $m_0$ for the equilibrium mass
function and $\rho_0$ for the equilibrium density. Write
\begin{align*}
 Y&=r(1+y),\qquad P=Y'=1+y+\dot y,\qquad U=\partial_{\rm proper}Y,\\
 \delta m&=m-m_0,\qquad h=\delta m/r,\qquad \Gamma^2=1-2m/Y+U^2 .
\end{align*}
Take the suprema of $|y|,|\dot y|,|U|,|h|$ to be small.
The principal stretches of Section 4, in logarithmic inverse form, are
$\alpha=\log(\sqrt D\,\Gamma/P)$ and $\beta=-\log(1+y)$
for each tangent. Define
$\Phi(\alpha,\beta)=e^{-\alpha-2\beta}\calE/\rho_0$
at fixed label. The exact mass equation gives
\begin{equation}
 (\delta m)'=m_0'[\mathcal F(h)-1],\qquad
 \mathcal F(h)=\sqrt D\,\Gamma\,\Phi(\alpha,\beta).
 \label{massF}
\end{equation}
At the origin in strain space $\Phi=1$,
$\Phi_\alpha=0$, $\Phi_\beta=2q$, and the three independent Hessian
entries are $k,0,4(K-q)$. Set $e=\dot y+(1-H)y$.
At $h=0$ the factor $\sqrt D\,\Gamma$ expands as
$1+Hy-(H+H^2/2)y^2+DU^2/2$ through second order.
Multiplication cancels the linear term and gives
\[
 2(\mathcal F(0)-1)=k e^2+[4K-3H(1+H)]y^2+DU^2
       +O(\epsilon)(e^2+y^2+U^2),
\]
where $\epsilon$ is the size of the data in the stated suprema,
unrelated to the profile parameter $\varepsilon$.

\hd{35}{Mass conservation and the scope of formation}
The partial derivative $\mathcal F_h$ at equilibrium is $-D$.
Let $\bar F_h=\int_0^1\mathcal F_h(\theta h)\,\dd\theta=-D+O(\epsilon)$
with the other variables held fixed. Integrating \eqref{massF} gives
\begin{align*}
 \delta m(R)&=\int_0^R I(r)m_0'[\mathcal F(0)-1]\,\dd r,\\
 I(r)&=\exp\left(\int_r^R m_0'\bar F_h\,\frac{\dd s}{s}\right).
\end{align*}
The coefficient in the exponent is $O(r^2)$ near zero. At equilibrium
$I=A\sqrt D$ since $\dd\log(A\sqrt D)/\dd z=Dm_0'$ and
$A_R\sqrt{D_R}=1$. For each fixed cut the integral of $m_0'/r$ is
finite. Thus $I/(A\sqrt D)=1+O_R(\epsilon)$ uniformly. The mass
variation consequently satisfies
\[
 \frac{\delta m(R)}{2\pi}
 =\calQ[y]+\int w D U^2\,\dd z+
 O_R(\epsilon)\int w(e^2+y^2+U^2)\,\dd z .
\]
The estimate in Section 7 controls the last integral by a fixed multiple
of the first two terms. Indeed it controls $y$ and $e-by/k$ in weighted
square norm with bounded $b$, and $D\ge1$. Choosing the neighborhood
small proves strict positivity unless $y=U=0$, when the constraint also
gives $\delta m=0$.

\subh{Consequence}
The surface mass is conserved by \eqref{motion}. Strong convergence
would set that mass equal to the equilibrium mass. Every sufficiently
late slice would then have to coincide exactly with the equilibrium by
the strict inequality above. In fact the set of such slices is closed by
continuity and open by the same neighborhood argument. Therefore the
whole connected evolution would have been static. \hfill$\square$

\focus{Two distinct conclusions follow. A large transit time is possible
during a smooth, horizonless collapse. Settling into the particular
stable sequence would require changing some part of the lossless,
spherically symmetric, fixed-material problem or the sense of convergence.
The argument excludes neither dissipation nor escape of energy in a
different model.}

\hd{36}{When the signal also gravitates}\label{startpulse}
Sections 26--29 follow a photon of negligible energy. Can an incoming pulse of fixed energy cross arbitrarily many radial scales when its own stress enters the Einstein equations? The wave can scatter before reaching the core. Outgoing matter can nearly cancel the inward flux of mass. And the redshift measured after exit can hide a large local blueshift.

\subh{The incoming radiation theorem}
Consider a spherical minimally coupled real massless scalar and any other matter satisfying the dominant energy condition, with no direct source in the scalar equation. Normalize advanced time $V$ at infinity and fix an interval $I=[0,T]$. Suppose a smooth untrapped region covers $I$ down to radius $a$, with nonnegative Misner--Sharp mass bounded above by $M$. Section 37 specifies the chart. Write $N$ for the incoming scalar profile as defined in Section 39. Its incident energy on $I$ is $\int_I N^2\,\dd V$. Let $P_j$ average over each of $2^j$ equal time bins.

\focus{\textbf{Theorem.} With an absolute constant $K$, for any integer $n\ge1$ such that $a\le 2^{-n}T$,
\[
 \sum_{j=1}^{n}\|N-P_{2j}N\|_{L^2(I)}^2\le K(M+T).
\]
Along any sequence with fixed $T$, uniformly bounded $M$ and $a\to0$, the incident profiles are relatively compact in $L^2(I)$. This requires no lower compactness threshold or uniform gap from trapping.}

For example $N_j(V)=A(V)\cos(jV/T)$, with fixed nonzero smooth envelope $A$, converges weakly to zero while retaining positive limiting energy. Such a sequence cannot obey all these hypotheses. The same holds for fixed energy concentrating into intervals of vanishing length. Failure of an untrapped chart could involve loss of smoothness or an incomplete development.

\subh{Relation to earlier results}
Mass monotonicity is classical \cite{hay}. Trapped-surface criteria use concentration or prescribed short-pulse data \cite{chr,anlim,flux}. Backscatter of spherical scalar waves has been estimated in \cite{malec}. High-frequency limits and null dust are linked in \cite{lukrod}. Here the estimate acts on the \emph{incident} time profile in a coupled solution. We bound the scattering correction directly, without a geometric-optics limit. Sections 37--42 give the proof. Sections 43--45 give stronger bounds when a compact annulus persists.

\subh{How to read the bound}
A bin average removes the variation inside one time bin. Its squared error is the incident energy that this approximation misses. An oscillation that repeatedly averages to zero costs that energy at every unresolved scale. The theorem limits the sum of all those costs. It does not forbid fine features carrying vanishing energy.

\hd{37}{Geometry of an incoming pulse}
Use advanced areal coordinates in a region $V\in I$, $a\le r<\infty$,
\begin{equation}
 g=-fX^2\dd V^2+2X\dd V\dd r+r^2\dd\Omega^2,\qquad
 f=1-2C=\theta^2>0,\quad C=m/r,\quad k=fX/2 .
 \label{advmetric}
\end{equation}
Here $X>0$ tends to one at infinity. The coordinate $r$ increases toward the past on $V=\mathrm{const}$. We require $0\le m\le M$ and classical field equations on the indicated region. No lower bound uniform in a family is imposed on $X$ or $f$. In the orthonormal frame of fixed-radius observers, let
\[
 (E,J,P,P_t)=4\pi r^2(T_{\hat0\hat0},-T_{\hat0\hat r},
                 T_{\hat r\hat r},T_{\hat\vartheta\hat\vartheta}).
\]
These are \emph{total} moments. Positive $J$ is outward. Set $A_\pm=E+P\pm2J$. The dominant energy condition gives $A_\pm\ge0$, $E\ge |P|,|J|$ and $0\le E-P\le2(E+J)$.

\subh{Field equations and two useful identities}
In \eqref{advmetric}, derivatives in $r$ hold $V$ fixed. The radial constraints and mass evolution are
\begin{equation}
 m_r=E+J,\qquad m_V=-fXJ,\qquad
 \frac{rX_r}{X}=\frac{A_+}{f}.\label{eflaw}
\end{equation}
Indeed the unit time and outward vectors are $(X\theta)^{-1}\partial_V$ and $(X\theta)^{-1}\partial_V+\theta\partial_r$. Substitution in $m_r=-4\pi r^2 T^V{}_V$, $m_V=4\pi r^2 T^r{}_V$ and $2X_r/(rX)=8\pi T_{rr}$ gives \eqref{eflaw}. In particular $m_r\ge0$ and $X\le1$. Differentiation and cancellation give
\begin{align}
 r k_r&=X[C-(E-P)/2],\label{kslope}\\
 m_V+\tfrac14 rf^2X_r&=\tfrac14 fX A_- .\label{budget}
\end{align}
An outward flux can make $m_V$ negative. The positive correction in \eqref{budget} measures focusing of the incoming rays. Its radial integral with measure $\dd r/r$ costs at most $1/4$ per unit of advanced time, no matter how small the central lapse becomes.

\focus{The proof uses both Einstein equations and the scalar equation. The mass constraint alone would bound only a signed flux and would miss a pulse crossing an outward stream.}

On a smooth region the same normalization has a direct clock interpretation. The null covector $-\dd V$ gives an affinely parametrized inward generator $-X^{-1}\partial_r$. Its frequency at fixed $r$ is $1/(X\theta)$, and its energy in units of the spherical Kodama vector $X^{-1}\partial_V$ is $1/X$. The normalization at infinity removes the freedom to reparametrize the pulse and turn an ordinary waveform into a rapidly oscillating one.

\hd{38}{An energy bound across radial scales}
Let $\phi$ be the physical scalar multiplied by $\sqrt{4\pi}$, so that $4\pi T^{\phi}_{ab}=\phi_a\phi_b-\tfrac12 g_{ab}|\nabla\phi|^2$. Define
\[
 \psi=r(\partial_V+k\partial_r)\phi,\qquad
 e_-=\frac{\psi^2}{X^2 f},\qquad e_+=\frac{r^2f\phi_r^2}{4}.
\]
Its radial moments are $E^\phi=P^\phi=e_-+e_+$ and $J^\phi=e_+-e_-$. The remaining matter satisfies the dominant energy condition. Thus
\begin{equation}
 \frac{\psi^2}{X}\le m_V+\tfrac14 rf^2X_r,\qquad
 2e_+\le m_r,\qquad r\phi_r^2\le X_r/X .
 \label{scalarpos}
\end{equation}
The quantity $\psi^2/X$ is the incoming contribution to $m_V$ at fixed radius. The outgoing contribution has magnitude $Xfe_+$. For any $a\le c<d$,
\begin{equation}
 \int_c^d\int_I\frac{\psi^2}{X}\,\dd V\,\frac{\dd r}r
 \le\frac{d-c}{2}+\frac14\int_I[X(V,d)-X(V,c)]\,\dd V .
 \label{logcost}
\end{equation}
Here $m(T,r)-m(0,r)\le r/2$. The same bound applies to the sum of incident contributions of several independently gravitating radial fields.

\subh{What reaches a given radius?}
The spherical wave equation $\partial_V(r^2\phi_r)+\partial_r[r^2(\phi_V+2k\phi_r)]=0$ reduces to
\begin{equation}
 \psi_r=-k\phi_r,\qquad
 \frac{(r\psi_r)^2}{X}=Xfe_+\le\tfrac12 Xm_r .
 \label{psieq}
\end{equation}
With $L_-=\psi^2/X$, monotonicity of $X$ gives $r(L_-)_r\le L_-+Xm_r/2$. Integrate the derivative of $(r-s)L_-$ over $[s,2s]$, then use \eqref{logcost} and $m(2s)\le s$. Writing $Z(r)=\int_I X(V,r)\dd V$ yields
\begin{equation}
 \int_I L_-(2s)\dd V
 \le 4\int_s^{2s}\int_I L_-\,\dd V\,\frac{\dd r}r+Z(2s)/2
 \le 2s+\tfrac32 Z(2s).\label{tracebound}
\end{equation}
The difference of $X$ in \eqref{logcost} telescopes when we sum over adjacent scales. To retain this gain at infinity we need an estimate on scattering. In particular $\psi$ need not be constant along an incoming ray.

\subh{A check on the signs}
Inward null radiation has $J=-E$ and $A_+=0$, so its contribution enters through $m_V$ in \eqref{budget}. Outgoing radiation has $J=E$, and the two terms on the left cancel for that component. A radial electric field has $J=0$ and $P=-E$, hence contributes to neither null component. These are algebraic tests of the signs, independent of the dynamics of the background.

\hd{39}{The scattering term and the metric}
Define the incoming profile by
\begin{equation}
 N(V)=\lim_{r\to\infty}\psi(V,r)
     =\psi(V,s)-\int_s^\infty k\phi_r\,\dd r .\label{news}
\end{equation}
Since $r^2 k^2\phi_r^2\le m_r/2$, the absolute integral from $D$ to infinity is at most $\sqrt{M/(2D)}$. The limit exists and $N$ belongs to $L^2(I)$. If $r\phi$ has a distributional limit, $N$ is its $V$ derivative. Indeed $rk\phi_r$ tends to zero in $L^2(I)$ along some radii going to infinity, by integration of $m_r$. This also identifies $N^2$ with the limiting incoming scalar flux, since $X\to1$. No outgoing radiation condition is imposed at small radius.

\subh{Why control of the angular pressure matters}
We need uniform estimates even if matter varies rapidly. In Sections 39--42 write $B=M+T$ and use $\lesssim$ for numerical constants. Introduce
\[
 W=\Gamma^V_{VV}=(\log X)_V+k_r+kX_r/X .
\]
Here $W$ is a connection coefficient, unrelated to the retarded time of Section 29. The angular Einstein equation gives
\begin{equation}
 W_r=-2k_r/r+2XP_t/r^2,\qquad
 k_V=kW+\frac{kX}{r}(-C-P+J).\label{bvmetric}
\end{equation}
For the two-dimensional metric in \eqref{advmetric}, $R^{(2)}_{Vr}=-W_r$, $\Box_{(2)}r=2k_r/X$ and $G^\vartheta{}_\vartheta=\Box_{(2)}r/r-R^{(2)}/2$. This proves the first identity. The second follows from \eqref{eflaw} and \eqref{kslope}.

The dominant energy condition in every radially boosted frame bounds $|P_t|$ by the energy density in that frame. Taking the infimum over rapidity gives
\[
 2|P_t|\le E-P+\sqrt{A_+ A_-}.
\]
In fact twice the boosted density is $E-P+(A_+ e^{2z}+A_- e^{-2z})/2$ for a suitable sign of the rapidity $z$. This formula also covers pure streams by a limit. It avoids dividing by the energy of either stream.

\focus{Using $|P_t|\le E$ alone would lose a factor of $1/f$ near trapping. The two null components can instead be estimated with opposite powers of $f$.}

\hd{40}{Uniform estimates on each radial band}
Fix $s\ge a$. In the following integrals the time range is $I$. The bound $m<r/2$ implies
\[
 \int_s^\infty m_r\,\frac{\dd r}{r^2}\le \frac1s,\qquad
 \int_s^\infty C\,\frac{\dd r}{r^2}\le \frac1{2s}.
\]
The first follows by parts. Using $A_-\le4E$, \eqref{eflaw} and $fXE=fXm_r+m_V$ gives
\begin{align*}
 \int_I\int_s^\infty\frac{XA_+}{fr^2}\,\dd r\,\dd V
 &=\int_I\int_s^\infty\frac{X_r}{r}\,\dd r\,\dd V\le T/s,\\
 \int_I\int_s^\infty\frac{Xf A_-}{4r^2}\,\dd r\,\dd V
 &\le\int_I\int_s^\infty\frac{Xf E}{r^2}\,\dd r\,\dd V\le B/s .
\end{align*}
In the second line integrate $m_V$ first, bounding the increment by $M$. Cauchy--Schwarz now bounds the integral of $X\sqrt{A_+A_-}/r^2$ by $2\sqrt{TB}/s$. Equations \eqref{kslope} and \eqref{bvmetric} give $\int_I\int_s^\infty |W_r|\,\dd r\,\dd V\lesssim B/s$.

\subh{Fixing the integration constant}
The $L^1(I)$ limit of $W$ at infinity is zero. Indeed at $r>4M$, $A_+\le2m_r$ gives $|\log X|\le4M/r$. Thus $(\log X)_V\to0$ in distributions on the open time interval. The other two terms in $W$ tend to zero in $L^1(I)$ along a subsequence by integrability on the tail, using $|k_r|+k X_r/X\le(C+2m_r)/r$. This fixes the limit without a derivative assumption at infinity.

Consequently $\int_I |W(V,r)|\,\dd V\lesssim B/s$ for $r\ge s$. By \eqref{bvmetric}, $|P|+|J|\le2E$, and the previous integral bounds,
\begin{equation}
 \int_I\int_s^{2s}|k_V|\,\dd r\,\dd V\lesssim B,\qquad
 \sup_{V\in I}\int_s^{2s}|k_r|\dd r\lesssim1 .\label{bandk}
\end{equation}
Finally $\phi_V=\psi/r-k\phi_r$ and \eqref{scalarpos} yield
\begin{equation}
 \int_I\int_s^{3s}\phi_V^2\,\dd r\,\dd V\lesssim B/s .\label{bandphi}
\end{equation}
Indeed $\int\!\int \psi^2/r^2\le M/s+T/(4s)$ on this band, and $\int\!\int k^2\phi_r^2\le T/(4s)$ follows from $X_r\ge rX\phi_r^2$.

\subh{Dependence on the size of the band}
For example the part of $\int\!\int|k_V|$ involving $kW$ costs at most $s\sup_{r\ge s}\int_I|W|\,\dd V/2$. The term with $P,J$ costs at most $2s\int_I\int_s^{2s} (XfE/r^2)\,\dd r\,\dd V$ since $k=fX/2$. Both costs are independent of $s$. This uniformity is what permits a sum from an interior scale all the way to infinity.

\hd{41}{Why backscatter cannot hide fast oscillations}
Let $\Delta_\tau u(V)=u(V+\tau)-u(V)$ with norm taken on the overlap of the two time intervals. We claim that
\begin{equation}
 \left\|\Delta_\tau\int_s^{2s}k\phi_r\dd r\right\|_2
       \lesssim \sqrt B\,(\tau/s)^{1/4},\quad 0<\tau\le\min(s,T) .\label{translate}
\end{equation}
No estimate on $\phi_{rV}$ is needed. Replace $\phi_r$ in the integral by $w/h$, where $w=\phi(V,r+h)-\phi(V,r)$ and $0<h\le s$. This moves a backward average of width $h$ onto $K=k\,\mathbf1_{[s,2s]}$, extended by zero. Denote that average by $K_h$. By \eqref{bandk} the variation of $K$ is bounded, so $\int|K-K_h|\dd r\lesssim h$. Both functions are between zero and $X(r)/2$ on their union of supports, by monotonicity of $X$. Hence the error at any time is at most
\[
 \left(\int_s^{3s}\frac{|K-K_h|^2}{X}\dd r\right)^{1/2}
 \left(\int_s^{3s} X\phi_r^2\dd r\right)^{1/2}
 \lesssim\sqrt{h/s}.
\]
The direction of averaging is essential when $X$ is small.

\subh{Comparing the two times}
Write indices 1 and 2 for values at $V$ and $V+\tau$. At each time $k_i|w_i|^2\le h/(2s)$ by the same weighted estimate. Split off the larger of $k_1,k_2$ to obtain
\[
 |k_2w_2-k_1w_1|
 \le \min(k_1,k_2)|w_2-w_1|
       +\sqrt{h/(2s)}\,|k_2-k_1|^{1/2}.
\]
After integration in $r$ and division by $h$, the first term has $L^2$ norm $\lesssim\sqrt B\,\tau/h$ by \eqref{bandphi}. For the second, Cauchy--Schwarz in $r$ and $\int\!\int|\Delta_\tau k|\le\tau\int\!\int |k_V|$ give $\lesssim\sqrt{B\tau/h}$. Set $h=\sqrt{\tau s}$ to prove \eqref{translate}.

Sum the geometric series over $s,2s,4s,\ldots$ and use \eqref{news} to pass to the limit. This proves
\begin{equation}
 \|\Delta_\tau(N-\psi(\cdot,s))\|_2
        \lesssim\sqrt B\,(\tau/s)^{1/4} .\label{exteriortransfer}
\end{equation}
The estimate includes waves already moving outward when the interval starts.

\subh{Details of the difference estimate}
The first contribution is bounded by $\sqrt{s}\|\Delta_\tau w\|_{L^2(V,r)}/(2h)$. By time integration and \eqref{bandphi}, $\|\Delta_\tau w\|_{L^2(V,r)}\lesssim\tau\sqrt{B/s}$. The second contribution squared is at most $(2h)^{-1}\int_{0}^{T-\tau}\int_s^{2s}|\Delta_\tau k|\dd r\,\dd V$, restricting to the overlap. Together with the averaging error this gives $\sqrt B$ times a constant multiple of
$\sqrt{h/s}+\tau/h+\sqrt{\tau/h}$. Under the stated choice of $h$ the middle term is the smallest. The two other terms decay by a factor $2^{-1/4}$ on each doubling of $s$.

\hd{42}{An exterior test using time averages}
On each bin of width $\ell$, the squared error from the bin mean is the double integral of squared pairwise differences divided by $2\ell$. Consequently, for $\ell=T2^{-l}\le s$, \eqref{exteriortransfer} gives
\[
 \|(1-P_l)N\|_2^2
 \lesssim \|\psi(\cdot,s)\|_2^2+B(\ell/s)^{1/2}.
\]
The right side uses contractivity of the orthogonal residual projection. Put $s_j=T2^{-j}$, $l=2j$, and average this inequality over $s_j\le s\le 2s_j$ with probability measure $\dd s/(s\log2)$. Since $X\le1$,
\[
 \|(1-P_{2j})N\|_2^2
 \lesssim \int_{s_j}^{2s_j}\int_I L_-(V,s)\dd V\,\frac{\dd s}{s}
          +B\,2^{-j/2}.
\]
The bands have disjoint interiors. Summing and applying \eqref{logcost} on $[s_n,T]$ proves the theorem. The estimate $\|N\|_2^2\lesssim B$ follows by averaging \eqref{news} over $[T/2,T]$, using the tail bound and \eqref{logcost}. Since the projections are nested,
\[
 \|N-P_{2n}N\|_2^2\lesssim B/n .
\]
For each fixed $n$, the estimate holds eventually along any sequence with $a\to0$. Bounded sets of bin averages are relatively compact in finite dimension. Taking $n$ large then treating finitely many exceptional profiles separately gives total boundedness in $L^2(I)$. \hfill$\square$

\subh{Physical content and a limiting case}
If a sequence converges weakly in $L^2(I)$, convergence must be strong. In particular it cannot carry a fixed amount of additional incident energy in oscillations that vanish weakly. This concerns the coupled scalar stress. A test field on Minkowski space with arbitrarily rapid oscillations would evade \eqref{scalarpos}.

For separately conserved inward radial null dust with $4\pi r^2 T^{\rm in}_{VV}=\mathcal L(V)$ as its only nonzero coordinate component, $\mathcal L/X$ replaces $\psi^2/X$ in \eqref{logcost}. Conservation follows by using the affine generator $-X^{-1}\partial_r$ and the volume factor $Xr^2$. For $b>a$,
\[
 \log(b/a)\int_I\mathcal L\,\dd V\le (b-a)/2+T/4 .
\]
This last estimate is an immediate focusing consequence. It holds on an annulus and requires no continuation of radial dust through its caustic at the center \cite{mos}.

\subh{An explicit concentration test}
For any measurable $S\subset I$, Cauchy--Schwarz on each bin bounds $\|P_{2n}N\|_\infty^2$ by $(4^n/T)\|N\|_2^2$. Hence
\[
 \int_S N^2\dd V\lesssim (M+T)\left(\frac1n+\frac{4^n|S|}T\right),
 \qquad a\le T2^{-n}.
\]
Taking $n$ large first shows that even a narrow spike sitting on a smooth background cannot retain a fixed amount of energy in the stated limit.

\hd{43}{Compactness and the central clock}\label{startcharged}
We now impose a physical restriction on radial tension. Allow a radial electric field, collisionless particles with $|e|/m_0\le1$, and neutral scalar or radial null streams. Here $e$ is particle charge, $m_0$ particle rest mass, and the charge convention gives the exterior term $Q^2/r^2$ in $f$. An arbitrarily fast particle population is allowed. We need only the moment representation below. The geometric identities apply also across finitely many smooth matching surfaces when $m,Q,X$ are continuous and the constraints hold on either side without surface sources.

\focus{\textbf{Clock theorem.} Suppose $C=m/r\ge1/3$ throughout $I\times[a,b]$ and the incoming cones extend to a regular untrapped center with the same matter bounds. For $\kappa=\sqrt3-1$,
\[
 \Delta\tau_c=Z(0)\le Z(a)\le K(a/b)^\kappa[Z(b)+b].
\]
Here $K$ is universal and $Z(b)\le T$ with exterior normalization. No return leg is required. The estimate at $a$ alone needs only the charge bound below at the inner boundary.}

At fixed radius $\dd\tau=\theta X\dd V$. The central observer measures frequency ratio $1/X(V,0)$ for incoming wavefronts of unit frequency at infinity. The claim controls the time interval between fronts. For example the fraction of exterior times with ratio at most $H$ is at most $H Z(0)/T$. There is no assertion about every isolated ray.

\subh{Charge and energy on an incoming cone}
Set $q=Q/r$ and $D=q^2/2$. The electric contributions to $(E,J,P)$ are $(D,0,-D)$. Write all others as $\int(1,v,v^2)\dd\mu$, with nonnegative energy measure, radial velocity $|v|\le1$ and $z=1+v$. For a particle let $\epsilon=e/(m_0\gamma)$ where $\gamma$ is its Lorentz factor in the fixed-radius frame. Thus $|\epsilon|\le\sqrt{1-v^2}$. For scalar or null streams take $v=\pm1$, $\epsilon=0$. Gauss' law on $V$ constant and \eqref{eflaw} read
\[
 Q_r=\theta^{-1}\int z\epsilon\,\dd\mu,\qquad m_r=D+\int z\,\dd\mu.
\]
Consequently $L=r(1-\theta)-|Q|$ satisfies
\[
 L_r\ge-\frac{1-\theta+|q|}{2r\theta}L .
\]
Regularity gives $L(0)=0$ with locally integrable coefficient, hence $|q|\le1-\theta$. This uses the subextremal local charge restriction, related to \cite{charge}, on each cone.

\hd{44}{A weight that controls arbitrarily fast infall}
Let $t_*=1/\sqrt3$, so $\theta\le t_*$ on the annulus. Define
\[
 B_*=\frac1{t_*(1+t_*)}=\frac{3\kappa}2,\quad
 F=\exp[B_*(\theta^2-q^2/2)],\quad F_*=F(\theta,1-\theta).
\]
This weight is bounded above and below by positive numerical constants. Since $r(\theta^2)_r=2(C-m_r)$ and $rq_r=Q_r-q$, the electric density cancels:
\begin{equation}
 r(XF)_r=2B_* C XF+\frac X{\theta^2}\int F
 [z^2-(2B_*\theta^2+B_*\theta q\epsilon)z]\,\dd\mu . \label{weightcl}
\end{equation}
Set $\Lambda=2(2B_*+B_*^2)\theta^2$ and $p(\theta)=F_*\min(1,\Lambda^2)$. The integrand including $F$ is at least $p(\theta)v$. This coefficient is independent of charge and vanishes to fourth order at $\theta=0$.

\subh{Proof of the pointwise estimate}
Put $\lambda=B_*\theta(2\theta+|q|)\le B_*\theta(1+\theta)\le1$. The bracket is at least $z^2-\lambda z$. For $v\ge0$ this is at least $v$ and $F\ge F_*$. For $v<0$ use
\[
 z^2-u z-u^2v=(z-u)^2+u(1-u)z\ge0,\qquad 0\le u\le1.
\]
If $\Lambda\ge1$, take $u=\lambda$. The function $F\lambda^2$ increases in $|q|$ since $2-B_* |q|(2\theta+|q|)>0$. At $|q|=1-\theta$ it is at most $F_*$. Multiplication by negative $v$ gives the desired direction.

If $\Lambda\le1$, use $|\epsilon|\le\sqrt{2z}$ and
$B_*\theta |q\epsilon|\le z/2+B_*^2\theta^2$. Now the bracket is at least $(z^2-\Lambda z)/2\ge\Lambda^2v/2$, and $F/F_*\le e^{B_*/2}<2$. This proves the claim.

\subh{The endpoint term}
Define $H(0)=0$, $H'(\theta)=p(\theta)/\theta^3$. The primitive is bounded even as $\theta\downarrow0$. Since $\theta_V=\theta XJ/r$, the lower bound from the integral in \eqref{weightcl} is exactly $r\partial_V H(\theta)$. This is where using a charge-dependent weight but a charge-independent coefficient of $v$ removes the need for a bound on the last ray.

The pointwise estimate also survives a mixture of inward and outward streams with different charges. All terms are integrated against the same nonnegative $\dd\mu$ at the event. Only after the charge has disappeared from the coefficient of $v$ do we use $\int v\,\dd\mu=J$ to recover the derivative of a single endpoint function.

\hd{45}{The sharp exponent and its physical cost}
For $\mathcal Y=\int_I XF\dd V$, Section 44 and $2B_*C\ge\kappa$ give
\[
 r\mathcal Y_r\ge\kappa\mathcal Y+r[H(\theta(T,r))-H(\theta(0,r))]
             \ge \kappa\mathcal Y-Kr.
\]
Integrate $(r^{-\kappa}\mathcal Y)_r\ge-Kr^{-\kappa}$ from $a$ to $b$. Since $\kappa<1$ and $\mathcal Y$ is comparable to $Z$, this proves Section 43. \hfill$\square$

\subh{Why the exponent cannot increase}
Use extremally charged static dust of Majumdar--Papapetrou type \cite{mp}. In areal radius take $Q=(1-t_*)r$ on $[a,b]$, $Q=(1-t_*)r^3/a^2$ inside and constant charge outside. Set $\theta=1-Q/r$, $m=Q-Q^2/(2r)$ and $r A'/A=Q/(r\theta)$ for the static lapse normalized at infinity. The dust has $4\pi r^2\rho=\theta Q_r$ and equal proper charge density, so the electric and gravitational accelerations cancel. On the annulus $C=1/3$ and $A=t_*(r/b)^\kappa$. The central lapse is a fixed positive multiple of $A(a)$. Thus $\Delta\tau_c=A(0)T$ attains this power. The density jumps can also be smoothed outside the annulus by a monotone continuation of $Q$ over fixed relative widths with $Q/r$ bounded away from one. Sharpness includes dust of unit specific charge.

\subh{Energy reaching the interior}
For $2a\le b$, \eqref{tracebound} gives $\int_I L_-(2a)\dd V\lesssim (T+b)(a/b)^\kappa$. For separately conserved incoming null dust use \eqref{logcost} on $[a,2a]$ with $X(r)\le X(2a)$ to obtain
\[
 \int_I\frac{\mathcal L(V)}{X(V,2a)}\,\dd V
 \le\frac{a/2+Z(2a)/4}{\log2}.
\]
Hence the incident dust energy is $O((T+b)(a/b)^\kappa)$ for \emph{every} profile. Cauchy--Schwarz also bounds $(\int_I\sqrt{\mathcal L}\dd V)^2$ by the right side times $Z(2a)$. At $T\asymp b$ a fixed normalized shape $\mathcal L=(E_{\rm in}/T)\,l(V/T)$ with $\int_0^1 l=1$ therefore satisfies $E_{\rm in}/b=O_l((a/b)^{2\kappa})$. A radial scalar can backscatter, so the inner flux bound alone cannot give that incident-energy claim for a scalar.

\hd{46}{What a distant observer can infer}
For a scalar the scattering estimate gives a useful refinement. Measure lengths in units of $b$, take $T$ fixed in those units and bound $M$ in the same units. Assume the hypotheses of Sections 36 and 43. For $2a\le d\le1$ the clock estimate applied at $d$ and \eqref{tracebound} on $[d/2,d]$ give $\|\psi(\cdot,d)\|_2^2\lesssim_T d^\kappa$. From \eqref{exteriortransfer},
\[
 \|\Delta_\tau N\|_2^2\lesssim_{M,T}d^\kappa+(\tau/d)^{1/2},
 \qquad 0<\tau\le\min(d,T).
\]
Take $d=\max\{2a,\tau^{1/(1+2\kappa)}\}$ for $0<\tau\le\min(1,T)$. For bins of width $\ell=T2^{-j}\le1$ this yields
\begin{equation}
 \|N-P_jN\|_2^2\lesssim_{M,T}
          a^\kappa+\ell^{\kappa/(1+2\kappa)} .\label{waveceiling}
\end{equation}
Only the clock exponent has been shown sharp. The power in \eqref{waveceiling} comes from the estimates on scattering and may admit improvement.

\subh{An example with a measurable time scale}
For $N=A\cos(2\pi 2^j V/T)$ with constant amplitude $A$, every bin average in $P_jN$ vanishes and the squared norm is $A^2T/2$. Restoring dimensions, if the compact annulus persists and $T/b,M/b$ are bounded with $T/b$ bounded away from zero, then
\[
 \frac{E_{\rm in}}b\lesssim
  (a/b)^\kappa+\big[T/(2^j b)\big]^{\kappa/(1+2\kappa)}
\]
for this profile. The simpler bound of Section 36 already forces decay of the energy in the simultaneous limit of many radial scales and many oscillations. It does so without any charge condition.

\focus{\textbf{Scope.} This is a necessary condition for the existence of a full incoming untrapped region. A trapped sphere, a breakdown of the solution, or loss of the assumed domain can each invalidate it. In the sharper result, redistribution can also remove the compact annulus. There is no deduction of an event horizon from a local flux measurement.}

The following collapsing example explains why an end-to-end test frequency can miss the compression. We then examine how a slowly varying field can maintain positive incident energy on a finite interval.

\hd{47}{Compactness during a transit}
A fixed-radius clock can also measure the time between an incoming ray and its outgoing continuation through the center. In a polar areal chart $g=-A^2\dd t^2+\theta^{-2}\dd r^2+r^2\dd\Omega^2$ covering the two legs, write this interval as $\mathcal T(r)=\int_{t_i(r)}^{t_o(r)}A(t,r)\dd t$. The polar lapse equation is $r\partial_r\log A=(C+P)/f$ at fixed $t$, with total radial stress in the fixed-radius frame. The null slopes are $\mp1/(A\theta)$, so
\begin{equation}
 \mathcal T'(r)=\theta_i^{-1}+\theta_o^{-1}
      +\frac1r\int_{t_i}^{t_o}\frac{C+P}{f}\,A\dd t .\label{twotimes}
\end{equation}
For $\mathcal T>0$ let $\bar H$ be the proper-time average of $(C+P)/f$ over that interval. Integrating this linear equation gives
\[
 \mathcal T(b)\ge\int_a^b(\theta_i^{-1}+\theta_o^{-1})
 \exp\left(\int_r^b\bar H(s)\frac{\dd s}s\right)\dd r.
\]
Thus $C\ge1/3$ and $P\ge0$ throughout the region \emph{between} the two legs imply $\mathcal T(b)/b\ge2\sqrt3\log(b/a)$. The weaker bound $\int_r^b(\bar H-1)\dd s/s\ge-D_0$ for every $r\in[a,b]$, with the same endpoint compactness, costs a factor $e^{-D_0}$. These are conditions on the intervening spacetime. Values of $C$ on the incoming ray alone cannot supply them.

\subh{A different source of radial stress}
A radial electric field has tension equal in magnitude to its density. In the next example the nearly stationary region has $C\to9/26>1/3$ while $(C+P)/f\to9/10$. This suffices to change the convergence of the travel integral.

Charged stationary Einstein clusters were studied in \cite{cluster}. The use of a double root to approach an unstable equilibrium has precedents in uncharged collapse \cite{jmn,ost}. We examine the combination of the two mechanisms with the full time and frequency map. The particles have a common radial motion at each label and isotropically distributed angular directions with one angular momentum magnitude. This is a cold distribution supported on a lower-dimensional subset of momentum space. The stress has finite jumps at the interfaces. The example is separate from the smooth solids of Sections 3--35.

\hd{48}{A contracting charged cluster}\label{startcounter}
Let $a\le s\le R$, $Y(0,s)=3s$, $y=Y/s$ and take
\[
 \mathcal M=\mu s,\quad Q=q_0s,\quad \ell^2=\tfrac23s^2,\quad
 \mu=\tfrac{27}{65},\quad q_0^2=\tfrac9{65},\quad n^2=\tfrac{243}{1625}.
\]
Here $q_0,n>0$, $n$ is the derivative of enclosed particle rest mass in $s$, $\ell$ the specific angular momentum and $\mathcal M=m+Q^2/(2Y)$. The specific charge is $q_0/n=\sqrt{25/27}$. We reuse $N$ for the comoving lapse, normalized by $N(t,R)=1$. Write
\[
 g=-N^2\dd t^2+(B/\Gamma)^2\dd s^2+Y^2\dd\Omega^2,\qquad
 B=Y_s,\quad U=Y_t/N,\quad f=\Gamma^2-U^2.
\]
In the radial rest frame the particle radial pressure is zero and $2p_t^{\rm part}/\rho_{\rm part}=\ell^2/(Y^2+\ell^2)$. The electric pressure is $-Q^2/(8\pi Y^4)$ radially. The mass evolution $m_t=-4\pi Y^2 p_rY_t$ conserves $\mathcal M$ because each shell conserves charge. The mass constraint and particle number give
\[
 4\pi Y^2B\rho_{\rm part}=\mu-q_0^2/y=n\Gamma\sqrt{1+\ell^2/Y^2}.
\]
The radial force equation, including the electric force, reads
\[
 \frac{N_s}{N}=\frac{B}{Y}\left(\frac{\ell^2}{Y^2+\ell^2}
 +\frac{Q Q_s}{Y\mathcal M_s-Q Q_s}\right)
 =\frac{B}{Y}h(y),\qquad h=\frac{\dd\log\Gamma}{\dd\log y}.
\]
This is also the radial Lorentz equation for each counterrotating particle, with tangential momentum $\ell/Y$. The zero-flux equation $\Gamma_t=U\Gamma N_s/B$ follows directly. Differentiating $\Gamma^2-U^2=f$ gives the shell acceleration. These relations imply the remaining angular equation by stress conservation and $Y_s>0$.

\subh{The inward branch}
Since $f=1-2\mu/y+q_0^2/y^2$, the constraints give
\[
 \Gamma^2=\frac{5(3y-1)^2}{13(3y^2+2)},\quad
 U=-\frac{y-1}{y}\sqrt{\frac{6(5y^2+12y-3)}{65(3y^2+2)}} .
\]
For $1\le y\le3$ we have $f\ge4/13$. Each shell approaches $y=1$ in infinite proper time.

All conserved profiles are initial data. In particular angular momentum fixes the tangential stress at later times, and no trajectory-dependent pressure has been prescribed. The electrovacuum mass ratio at the surface is $Q/\mathcal M=\sqrt{65}/9<1$, whereas the compactness governing trapping is $C=\mu/y-q_0^2/(2y^2)$. The distinction matters at the limiting radius.

\hd{49}{Ordering the shells and closing the center}
Here $h=3y(y+2)/[(3y-1)(3y^2+2)]\le9/10$. Put $K=\Gamma|U|$. Differentiating $Y_t=NU$ at fixed $t$ gives
\[
 \frac{\dd B}{\dd y}=\frac{hB}{y}+\frac{U_y}U(B-y),\qquad
 B=y+K(y)\int_y^3\frac{1-h(u)}{K(u)}\,\dd u .
\]
Thus $B\ge y$, with $B-y=O((y-1)|\log(y-1)|)$ near one. To construct the shells, evolve $Y(t,R)$ by the surface equation and solve $s y_s=B-y$ inward. The logarithmic behavior prevents reaching one at finite $\log(R/s)$. Differentiating this spatial equation in time recovers the lapse equation with $N=Y_t/U$. At $t=0$ the solution is $y=3$ throughout. The lapse satisfies $1\ge N\ge(Y/Y_R)^{9/10}$, $Y_R=Y(t,R)$. At every finite cut this is a positive lower bound.

\subh{A regular core}
Use a static ball $r\le a$ with $(\mathcal M,Q)=(\mu,q_0)r^3/a^2$, $x=(r/a)^2$, $f_c=1-2\mu x+q_0^2x^2$ and
\[
 r A_c'/A_c=H_c=x(\mu-q_0^2x)/f_c,\qquad A_c(a)=\sqrt{4/13}.
\]
Here $4\pi r^2\rho_{\rm part}=3x(\mu-q_0^2x)$. The circular particle speed squared $\beta$ and specific charge $e_c$ are fixed by force balance and Gauss' law:
\[
 \beta=H_c-\frac{q_0^2x}{\mu-q_0^2x}
 =\frac{x(\mu^2-q_0^2)}{f_c(\mu-q_0^2x)},\qquad
 e_c^2=\frac{q_0^2 f_c}{(\mu-q_0^2x)^2(1-\beta)} .
\]
On $[0,1]$, $\beta$ increases from zero to $2/5$, and $e_c^2\le25/27$. For the latter comparison the numerator of $25/27-e_c^2$ after clearing positive factors is $(1-x)(3x^3-33x^2-15x+325)$. All densities are finite for fixed $a$. The particles may carry different conserved specific charges on different circular orbits.

The core is surrounded by a Reissner--Nordstr\"om gap of parameters $(\mu a,q_0a)$ ending at $Y(t,a)>a$. The exterior of the moving ball has parameters $(\mu R,q_0R)$. The fields in both vacuum regions obey $f\ge4/13$.

\hd{50}{Junctions and the arrival map}
At each moving edge orient the unit normal toward increasing radius. The two independent mixed extrinsic curvatures from the electrovacuum side are
\[
 \frac{\Gamma}{Y},\qquad
 \frac{\dd U/\dd\tau+\partial_Y f/2}{\Gamma}
 =\frac{\Gamma h}{Y},
\]
where the partial derivative holds the exterior parameters of that edge fixed. These equal the comoving values by Section 48. At $a$ the static lapse and its logarithmic slope match. Charge and radial traction are continuous at all three junctions. There are no surface sources. The total stress satisfies the dominant energy condition. For each finite cut, the bounded radial metric and positive lapse bound imply escape from the moving annulus. The inner boundary clock is comparable to gap time since $\Gamma/f$ is bounded above and below. Core and gap signals can reach the boundary, and the outer surface always lies outside the outer electrovacuum horizon. This gives future escape from every event of the construction.

\subh{An exact reduction for radial rays}
Set $w=\log[2/(y-1)]$, $z=\log(R/s)$ and
\[
 u=\frac{|U|}{y-1},\quad D_1=\frac{B-y}{y-1},\quad
 F_i=D_1+\frac{uB}{\Gamma},\qquad F_o=D_1-\frac{uB}{\Gamma}.
\]
The null slopes $\dd t/\dd s=\mp B/(\Gamma N)$ give $\dd w/\dd z=F_i$ on entry and $F_o$ on exit, with $z$ decreasing during exit. At either boundary, advanced and retarded time derivatives with respect to $w$ equal $s p_-(w)$ and $s p_+(w)$, respectively, where
\[
 p_\pm=\frac1{u(\Gamma\pm U)} .
\]
Let $w_0,w_1,w_2,w_f$ be the values at surface entry, gap entry, gap exit and surface exit. In units $a=1$ put
\[
 t_c=\int_0^1\frac{\dd r}{A_c\sqrt{f_c}},\qquad
 G(y)=\int_1^y\frac{\dd v}{1-2\mu/v+q_0^2/v^2}.
\]
Matching through the static region gives
\[
 \int_{w_1}^{w_2}p_+(w)\dd w=2[t_c+G(y(w_1))],\qquad
 \frac{\dd w_2}{\dd w_1}=\frac{p_-(w_1)}{p_+(w_2)}.
\]
The second equality follows by differentiation since $p_+-p_-=2(y-1)/f$. Thus $w_2-w_1$ is bounded and the derivative tends to one as $w_1\to\infty$.

\hd{51}{Finite outside delay and large local blueshift}
At large $w$, $F_i,F_o=w/10+O(1)$. Indeed $D_1=(\Gamma u)(w)\int_0^w [(1-h)/(\Gamma u)](v)\dd v$, with exponential convergence of the integrand to a positive constant. Also $F_i>0$, $F_o(0)<0$. Let $w_*$ be the last zero of $F_o$. For entry in $0\le w_0\le\log2$, corresponding to $2\le y_0\le3$, $w_1\to\infty$ uniformly. For sufficiently large cuts,
\[
 \log(R/a)=\int_{w_0}^{w_1}\frac{\dd w}{F_i(w)}
           =\int_{w_f}^{w_2}\frac{\dd w}{F_o(w)},\qquad w_f>w_* .
\]
For $j=i,o$ define $C_j(w)=\lim_{L\to\infty}[\int_w^L \dd v/F_j(v)-10\log L]$ on these positive branches. The limits exist by the displayed asymptotics. $C_o$ decreases from $+\infty$ to $-\infty$ because the integral diverges at its smooth lower zero. Hence $w_f\to w_\infty=C_o^{-1}(C_i(w_0))$. Differentiating the finite integrals first gives
\[
 \frac{\dd w_f}{\dd w_0}
 =\frac{F_o(w_f)}{F_i(w_0)}
   \frac{F_i(w_1)}{F_o(w_2)}\frac{\dd w_2}{\dd w_1}
 \longrightarrow \frac{F_o(w_\infty)}{F_i(w_0)} .
\]
As in Section 29 compare to a prompt outward marker at entry. The limits
\[
 \frac{\Delta W}{R}\longrightarrow\int_{w_0}^{w_\infty}p_+\dd w,\qquad
 \frac{\nu_{\rm out}}{\nu_{\rm in}}\longrightarrow
 \frac{p_-(w_0)F_i(w_0)}{p_+(w_\infty)F_o(w_\infty)}
\]
are finite and strictly positive on this whole interval. For entry at $y_0=3$ numerical quadrature gives $65.55950$ and $0.308732$ respectively.

\subh{Where the frequency change occurs}
Arrival at the center has proper-time derivative $A_c(0)a\,p_-(w_1)F_i(w_1)/F_i(w_0)$ with respect to $w_0$. Since $w_1\asymp(R/a)^{1/10}$, division into the entry derivative $R p_-(w_0)$ gives $\nu_c/\nu_{\rm in}\asymp(R/a)^{9/10}$. Along each incoming ray $w$ grows uniformly with $z$, hence $C=\mu/y-q_0^2/(2y^2)\to9/26$. A common interval $3a\le r\le cR$ for some fixed $c>0$ therefore has $C\ge1/3$ as $R/a$ grows. The central observer sees a progressively shorter pulse.

\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$R/a$ & $\Delta W/R$ & $\nu_{\rm out}/\nu_{\rm in}$ \\
\midrule
$10$ & 18.410776 & 0.33694572\\
$10^3$ & 35.631270 & 0.30885592\\
$10^6$ & 50.559192 & 0.30873323\\
$10^{12}$ & 61.791586 & 0.30873182\\
$e^{120}$ & 65.559129 & 0.30873179\\
\bottomrule
\end{tabular}\par
\smallskip
\textit{Surface entry at $y_0=3$. The exterior frequency converges much earlier than the delay.}
\end{center}

\hd{52}{How precisely must the collapse be prepared?}
The time of photon entry ranges over an exterior interval of order $R$. The initial angular momenta of the particles are much more restricted. Keep $\mu,q_0,n$ and the initial radii fixed. Change $\ell^2/s^2$ from $2/3$ to $2/3-\eta$, where $0<\eta\ll1$, and use the new inward root of the constraint. Then
\[
 \Gamma_\eta^2=\frac{(\mu-q_0^2/y)^2}{n^2[1+(2/3-\eta)/y^2]},
 \qquad U_\eta^2(1)=12\eta/65+O(\eta^2).
\]
Throughout $1\le y\le3$ the increase in $\Gamma^2$ is comparable to $\eta$. Thus $K_\eta=\Gamma_\eta|U_\eta|\asymp\sqrt{(y-1)^2+\eta}$. The function $h_\eta=\dd\log\Gamma_\eta/\dd\log y$ decreases with this change and stays positive. The Jacobian expression still holds, with
\[
 I_\eta(y)=\int_y^3\frac{1-h_\eta(v)}{K_\eta(v)}\,\dd v,\qquad
 B_\eta=y+K_\eta I_\eta .
\]
In particular $I_\eta(1)\le C_1+C_2\log(1/\eta)$ for constants independent of the cut and of small $\eta$.

\subh{An incoming ray tests the preparation}
Until contact with the core, $y$ increases outward on each time slice since $s y_s=K_\eta I_\eta\ge0$. Hence the incoming ray stays in $y\ge1$ if the gap remains open until the ray enters it. Along that ray
\[
 \frac{\dd I_\eta}{\dd z}
 =(1-h_\eta)\left(I_\eta+\frac{B_\eta}{\Gamma_\eta^2}\right)
 \ge \tfrac1{10}(I_\eta+c_0),\qquad z=\log(R/s)
\]
for some $c_0>0$. Integrating all the way to $s=a$ and comparing with $I_\eta(1)$ gives the necessary condition
\[
 \eta\le C_3\exp[-C_4(R/a)^{1/10}],\qquad C_4>0.
\]

\focus{This estimate concerns a specific one-parameter direction and preservation of the separated core and annulus through the first passage. Once the gap closes the model with one radial stream on each shell no longer describes that contact. The estimate predicts neither a trapped surface nor the signal delay after contact.}

\hd{53}{Positive incident energy on a finite interval}
Can the clock theorem alone force \emph{all} incident scalar energy to vanish? A prepared field shows why that inference fails. We give a local-in-time solution with a regular center, a compact annulus, an asymptotically flat end and positive incident scalar energy independent of the inner radius. The interior has balanced ingoing and outgoing components from the start. This does not describe a pulse arriving at an initially empty core.

\subh{A time-dependent scalar with static stress}
Take $b=1$. On $a\le r\le1$ prescribe $Q=q_0r$, $m=C_*r$ with $C_*=9/26$, $f_*=4/13$. For $r\le a$ use the core mass and charge of Section 49. In static time use $\phi=c t$ for a small fixed $c>0$. Such time dependence is classical \cite{wyman}. It solves the wave equation and contributes $Y_c=c^2r^2/(2A^2)$ to each of $E,P,P_t$. Put $D=Q^2/(2r^2)$ as before. The lapse satisfies
\[
 r A'/A=(C-D+Y_c)/f,\qquad A(1)=\sqrt{f_*}.
\]
On the annulus, with $h=9/10$,
\[
 A^2=(f_*-d)r^{2h}+dr^2,\qquad d=\frac{c^2}{2f_*(1-h)} .
\]
Hence $Y_c=O(c^2r^{1/5})$. In the core the linear equation for $A^2$ has homogeneous solution proportional to $A_c^2$ of Section 49. Its forcing in $\dd A^2/\dd r$ is $c^2r/f_c$, so the change from the solution with the same boundary value and zero forcing is $O(c^2a^2)$. Thus $A^2\asymp a^{2h}$ there and $Y_c=O(c^2 a^{1/5} x)$.

\subh{Particle balance}
Take circular charged particles with dimensionless density $E_p$, speed squared $\beta$ and specific charge $e_p$ given by
\[
 E_p=m'-D-Y_c,\quad \beta=\frac{rA'}A-\frac{Q Q'}{rE_p},
 \qquad e_p=\frac{\theta Q'}{E_p\sqrt{1-\beta}} .
\]
These are respectively the mass, radial force and charge equations. At $c=0$ the annular values are $E_p=18/65$, $\beta=2/5$ and $e_p^2=25/27$. In the core $E_p,\beta$ are comparable to $x$ at zero forcing. Their changes are $O(c^2a^{1/5}x)$ and the charge remains uniformly below one by Section 49. Thus small $c$ works for every $a$. At the interfaces the induced metric, extrinsic curvature, charge and normal scalar derivative match, since $A,f,Q,Y_c-D$ are continuous and the static normal derivative vanishes.

\hd{54}{A finite-mass exterior for the prepared field}
Use auxiliary advanced time $v$ with $X(v,1)=1$ and $t=v$ at the boundary. In $r\ge1$ keep $Q=q_0$, omit particles, and put $w=r\phi_r$, where the derivative holds $v$ fixed. With $\psi$ defined using $v$, solve
\begin{align*}
 X_r&=Xw^2/r,& m_r&=q_0^2/(2r^2)+fw^2/2,&
 \psi_r&=-kw/r,\\
 k&=Xf/2,& k_r&=X(C-D)/r,&
 (\partial_v+k\partial_r)w&=-\psi/r-k_r w .
\end{align*}
The boundary data are $m=C_*$, $\psi=c/2$, $w=-c/f_*$. For initial data continue the static solution a short distance into the exterior, using $w=-cr/(2k)$ and the radial equations. Extend $w$ smoothly and nonpositively to zero by radius two, then integrate the radial constraints. The static collar gives compatibility at the corner.

\subh{Existence on a common interval}
Here are details of the local iteration. For trial functions with $\sup(r|w|+r^2|w_r|)\le Kc$ integrate the first three equations at each $v$. They give $1\le X\le1+O_K(c^2)$, $m\le\mu+O_K(c^2)<1/2$, $k$ bounded below, $k_r=O(r^{-2})$, $k_{rr}=O(r^{-3})$ and $|\psi|\lesssim_K c$. Freeze $k,\psi$ in the transport equation and solve along outward characteristics from the initial cone or boundary. Along them $r$ changes by at most a constant times elapsed time. The source and its radial derivative, including the linear term, are bounded by $O_K(c/r)$ and $O_K(c/r^2)$ in the ball. At the boundary the transport equation fixes $w_r=O(c)$ since $k$ is bounded below. Choosing $K$ above the data bounds and then the time interval short preserves the ball.

For two inputs at distance $\delta=\sup r|\Delta w|$, radial integration gives $|\Delta X|+|\Delta m|+|\Delta k|+r|\Delta k_r|\lesssim_K c\delta$ and $|\Delta\psi|\lesssim_K\delta$. The difference equation with zero inflow data therefore contracts in this norm by a factor $O_K(v_{\max})$. The limit is Lipschitz and the radial formulas give continuous $k_r,\psi_r$. Differentiation along characteristics with the compatible data recovers continuous first derivatives of $w$ and then higher regularity on the exterior. No coefficient or initial datum here depends on $a$.

\subh{Why the exterior is compatible}
An extension of $w=-cr/(2k)$ on the whole exterior would represent a time-linear scalar with infinite total mass. Only a short static collar is used. There $\psi=cr/2$ satisfies the radial equation, and $(kw)_r=-c/2=-\psi/r$ verifies the transport equation in the stationary limit. Thus the data at $v=0,r=1$ agree to every order. The cutoff is in the initial field outside the collar. It does not appear in the evolution law.

\hd{55}{What the prepared field does and does not show}
The radial construction must satisfy the time constraint as well. The residual
\[
 \mathcal R=m_v-\frac{\psi^2-k^2w^2}{X}
\]
satisfies $\partial_r\mathcal R=-w^2\mathcal R/r$ by substitution of Section 54, and $\mathcal R(v,1)=0$. Reconstruct $\phi$ from $\phi(v,1)=cv$ and $\phi_r=w/r$. The transport equation and the boundary value give $\phi_v=(\psi-kw)/r$. This verifies the full scalar equation. The angular Einstein equation follows from the remaining equations and conservation, since $r>0$. The exterior collar has the same boundary data for all times considered. In particular the radial traction and normal scalar derivative agree with Section 53.

\subh{Normalization and incident energy}
The iteration preserves $w\le0$. Indeed the radial equation then gives $\psi\ge c/2$, and the transport equation has negative source at $w=0$. The limits $X_\infty=1+O(c^2)$, $m_\infty<\infty$ and $\psi_\infty\ge c/2$ exist uniformly. The limiting constant of $\phi$ is independent of $v$ and may be subtracted. Since $w=0$ initially outside radius two and $r\phi_v=\psi-kw\to\psi_\infty$, the usual radiation field exists after this subtraction.

Use $\dd V=X_\infty(v)\dd v$ so $N=\psi_\infty/X_\infty$. On a common interval of fixed positive length the incident energy is bounded below by a positive constant times $c^2 T$, independently of $a$. The interior scalar contributes exactly zero net $m_v$ because its two pieces have equal magnitude. In the original time normalization $X=A/\theta$ and each one-way contribution at radius $r$ is $c^2r^2/(4X)$. At $r=a$ it is $O(c^2a^{2-h})$, in agreement with the penetration bound.

\focus{\textbf{Three different experiments.} A transparent test ray can return with ordinary frequency and delay. A coupled wave cannot retain arbitrary fine temporal structure at fixed energy in a full untrapped region. A prepared slowly varying field can supply finite incident energy with very little inward energy at small radius. The last statement only concerns the exhibited finite interval.}

The prepared data include an interior field and use cold matter with interfaces. They give no formation theorem, no prescribed later termination of the incident radiation, and no example of a fixed-energy pulse crossing an initially unexcited center.

\hd{Appendix A}{A local check at the free surface}
Bulk wave speeds alone can miss a surface instability. Here we check
the principal elastic energy with coefficients frozen at the surface, in
a flat half-space. This separate calculation uses physical displacements,
so the free trace is included. Curvature, background gradients and metric
perturbations are outside this local test.

\subh{Static energy in the material frame}
Let $I+M$ be a spatial deformation gradient in locally normalized reference
coordinates. The energy per initial volume is
$\det(I+M)\calE$ with $B=(I+M)^{-1}(I+M)^{-\trr}$. Through second order,
\[
 E=-\tfrac12(M+M^\trr)+
 \tfrac12\{M^2+(M^\trr)^2+MM^\trr\}.
\]
For a plane deformation in the normal and one tangent direction, the Hessian
of this volume energy divided by the background $\rho$ has quadratic form
\[
 k M_{11}^2+\ell M_{22}^2+c M_{12}^2+g_* M_{21}^2+2g_*M_{12}M_{21}.
\]
This follows by expanding \eqref{energy} with the determinant included.
The linear term in the normalized energy is $-q M_{22}$, a tangential
divergence. Normalize a nonzero tangential wave number to one by dilation.
Use normal coordinate $s<0$ and tangential coordinate $t_1$. For displacements
$U(s)\cos t_1$, $W(s)\sin t_1$, integration over a period gives, up to
a positive factor,
\[
 \int_{-\infty}^0 \left[k U'^2+\ell W^2+c U^2+g_* W'^2-2g_*UW'\right]\dd s.
\]
The other phase pair is equivalent. The transverse polarization has
integrand $g_*|Z'|^2+\mu|Z|^2$. Zero tangential frequency gives just the
positive normal derivative terms.

\subh{An exact boundary estimate}
For $p=(U,W)^\trr$ define
\[
 D_0=\diag(k,g_*),\quad C_0=\begin{pmatrix}0&0\\-g_*&0\end{pmatrix},
 \quad T_0=\frac1{100}\begin{pmatrix}34&-51\\-51&80\end{pmatrix}.
\]
Completing a square rewrites the plane integral as
\[
 \int_{-\infty}^0
 \left\{\big|D_0^{1/2}p'+D_0^{-1/2}(C_0-T_0)p\big|^2
              +p^\trr S_0p\right\}\dd s+p(0)^\trr T_0p(0),
\]
where $S_0=\diag(c,\ell)-(C_0-T_0)^\trr D_0^{-1}(C_0-T_0)$.
The determinant of $T_0$ is $119/10000$. Substitution of
$H_R=4001/4000$ gives $(S_0)_{11}>3/1000$ and
$\det S_0>9/10000$ by rational arithmetic. Both matrices are positive
definite. This controls the frozen half-space energy with unrestricted
boundary values, ruling out an exponentially growing elastic surface mode
of this principal problem. Sections 9--17 treat finite wavelengths including gravity.

\hd{Appendix B}{The fluid bound without a density cap}
\textbf{Proposition.} Consider a regular static isotropic perfect-fluid
star with $0\le p\le\rho$, smooth interior, $f>0$, free surface $p(R)=0$,
and a Schwarzschild exterior. Assume $0\le c_{\rm ad}^2\le1$ and a
nonnegative adiabatic radial form. Then $L<6.99R$. The proof uses no
monotonicity or upper bound on $\rho$ relative to its interior average.
We make no sharpness claim.

\subh{B.1\quad What radial stability supplies}
Use symbols local to this appendix,
\[
 x=2m/r,\quad f=1-x,\quad u=8\pi r^2\rho,\quad v=8\pi r^2p,\quad
 H=\frac{x+v}{2f},\quad E=\frac{r}{A\sqrt f}.
\]
The mass and hydrostatic equations give
\begin{equation}
 \dot x=u-x,\qquad \dot v=2v-(u+v)H,\qquad
 \dot A/A=H,\qquad \dot E/E=1-H+\frac{u-x}{2f}.
 \label{ftov}
\end{equation}
Thus pressure is nonincreasing. Since $\rho(s)\ge p(s)\ge p(r)$ for
$s\le r$, integration gives $v\le3x$. We have $u\ge v$ with no upper
restriction on $u$ in the proof.

For $\zeta=r^2\xi/A$, the standard radial pulsation numerator
\cite[eqs.~(13)--(17)]{kr} is
\[
 \mathcal P[\zeta]=\int_0^R\frac{(\rho+p)A^3}{r^2\sqrt f}
 \left[c_{\rm ad}^2(\zeta')^2-
 \left(H^2+4H-\frac vf\right)\frac{\zeta^2}{r^2}\right]\dd r .
\]
Modify the $r/A$ trial \cite[Appendix B]{shibata} by a function of the
isotropic compactness variable $b^2/f$ of Karageorgis and Stalker
\cite[eq.~(5.14)]{ks}. Put
\[
 g=x+v,\qquad b=2-x+v,\qquad V=1-2f/b^2,\qquad \xi=rV/A .
\]
The crucial cancellation is $\dot V=2(4fv-g^2)/b^3$, independent of $u$
by \eqref{ftov}. The trial is regular. A nonzero surface value of
$(\rho+p)c_{\rm ad}^2$ can be handled by multiplying $\zeta'$ by a
smooth cutoff on $[R-\eta,R]$ and integrating from zero. The derivative
stays bounded and the form error tends to zero for each fixed star.

Replacing $c_{\rm ad}^2$ by unity increases the derivative term. Consequently
\begin{align}
 0\le8\pi\mathcal P[\zeta]&\le\int_0^R E J\,\dd r/r,\nonumber\\
 J&=(u+v)\left\{[(3-2H)V+\dot V]^2-(H^2+4H-v/f)V^2\right\}.
 \label{fluidI}
\end{align}
Only this single trial inequality is needed below.

\hd{Appendix B continued}{A certificate on an unbounded density range}
\subh{B.2\quad The multiplier}
Let $P=\sum P_{ij}x^i v^j$ with rows and columns starting at zero. Use
\[
 (P_{ij})=\begin{pmatrix}
 1374&9272&-15604&9351&-805&-1466\\
 7030&-43469&72136&-32749&3041&0\\
 -15874&56307&-80000&17672&0&0\\
 -210&-8843&17098&0&0&0\\
 12385&-14959&0&0&0&0\\
 -4713&0&0&0&0&0
 \end{pmatrix},\qquad F=\frac{P}{1000f}.
\]
For $\lambda=1092/1000$ it suffices to verify
\[
 \frac1E\frac{\dd(EF)}{\dd\log r}>1+\lambda J,\qquad F(x,0)<6.99f .
\]
Indeed $EF\to0$ at the center and $E(R)=R/f(R)$. Integrating and using
\eqref{fluidI} gives $L\le L+\lambda\int EJ\,\dd\log r
<R F(x_R,0)/f_R<6.99R$.

\subh{B.3\quad Integer polynomials}
Define $U=b(b^2-2f)$ and $Y=2(4fv-g^2)$. Thus $b^3 V=U$ and
$b^3\dot V=Y$. Clearing denominators gives
\begin{align*}
 I={}&[3g^2-28fg+36f^2-4xf]U^2+8f(3f-g)UY+4f^2Y^2,\\
 D={}& b^6\big[(4-12x-2v+6u)P+4f(u-x)P_x\\
 &\qquad +(8fv-2(u+v)g)P_v-4000 f^2\big]-1092(u+v)I,\\
 T={}&6990 f^2-P(x,0).
\end{align*}
The first inequality has residual $D/(4000 f^2 b^6)$ and the second
has residual $T/(1000 f)$. Check $D|_{u=v}$, $\partial_u D$ and $T$
after substituting $v=3xt$ on the unit square in $x,t$. Positivity of
the first two gives $D>0$ for every $u\ge v$ by affinity.

\subh{B.4\quad Reproducing the three sign tests}
Convert to tensor Bernstein coefficients as in Section 17 with both upper
endpoints one and the same degree $n$ on both axes. If all coefficients
are positive, accept the box. Otherwise halve both axes and recurse on
all four children. To halve a row, average neighboring entries repeatedly.
The left edges give the left child and the reversed right edges give the
right child. Repeat for the columns. Exact arithmetic gives
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Polynomial & $n$ & Accepted boxes & Maximum depth & Least coefficient\\ \midrule
$D|_{u=v}$ &12&55&7&64\\
$\partial_u D$&11&103&7&$3952715/473088$\\
$T$&5&22&3&$4059/20480$\\\bottomrule
\end{tabular}
\end{center}
Strict positivity on all boxes proves the proposition. \hfill$\square$

\hd{Conclusion}{What the comparison establishes}
The static examples separate compactness from transit time. Their surface
lies just inside the exterior photon sphere, at $R/M=2+4000/4001$.
They grow in both mass and radius. In the material of Section 4,
a displaced shell develops radial stress even though its equilibrium
radial pressure vanishes. Moving the cut to a different phase can
destroy stability at the same compactness.

\subh{Which properties force a finite delay?}
For fluids, one radial trial and hydrostatic balance suffice for the
bound in Appendix B. For solids the response to oblique waves also
constrains the radial form. This yields the bounds in Sections 22--25
without fixing density profiles. The best fluid constant and the sharp
material speed thresholds are open here. The obstruction in Sections
20--21 uses a label-independent isotropic energy, a restriction on the
reference geometry, a central sign condition and zero radial pressure.
It allows no conclusion about a general solid with nonzero radial pressure.

\subh{What can form?}
A signal sent at the start of collapse can spend arbitrarily many light-crossing times of the initial radius in a regular body. This example has finite
inward speed initially and approaches an unstable configuration. It
requires a designed stress response. The strict mass minimum of the
stable stars separately excludes strong settling in the conservative
spherical problem. Neither calculation establishes a robust dynamical
route to a stable long-delay star.

The isolated-mode argument assumes regular solutions. It leaves the
nonlinear free-boundary evolution and secular growth open. The test-ray calculation supplies no echo amplitude. Rotation and semiclassical effects remain outside the analysis.

\subh{What an exterior pulse tests}
A long radial path and a large received redshift are independent in the examples. A finite-energy pulse introduces a further constraint. In a smooth untrapped region reaching all radial scales, bounded mass limits the energy in fine time structure of the incident scalar field. The stronger central bound needs a persistent compact annulus and a restriction on electric charge. Neither argument determines the fate of an arbitrary signal after a shock or proves that failure of regular coverage produces a black hole.

\subh{Contributions and verification}
{\small Aiden Smith posed the question and directed the investigation.
OpenAI Codex (GPT-6) performed the literature searches, developed the
constructions and arguments, wrote and ran the symbolic and numerical checks,
and drafted and typeset the text. Numerical searches suggested the matrix and polynomial certificates. Their sign checks use exact arithmetic. Tools included Python, SymPy, NumPy, SciPy and CVXPY. No formal proof-assistant verification
or independent human review is claimed. Preprint dates refer to the cited versions.}

\hd{End matter}{References}
\begingroup
\makeatletter\def\section{\@ifstar\@gobble\@gobble}\makeatother
\fontsize{9.0}{10.3}\selectfont

\endgroup
\end{document}